\documentclass[11pt,a4paper]{article}

\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[textwidth=159mm,top=26mm,bottom=23mm,headheight=23pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{amsmath,amsthm,mathtools,newpxtext,newpxmath}
\usepackage{microtype,booktabs,array,enumitem,needspace,fancyhdr,xcolor}
\usepackage[explicit]{titlesec}
\definecolor{Pine}{HTML}{00645F}
\definecolor{Ink}{HTML}{192D39}
\definecolor{Ore}{HTML}{98371B}
\definecolor{Line}{HTML}{91A3B0}
\usepackage{hyperref,bookmark}
\definecolor{link}{HTML}{14556B}
\hypersetup{colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,bookmarksnumbered=true,bookmarksopenlevel=1,bookmarksopen=true,pdftitle={The Riemann Hypothesis for Heat-Deformed High Derivatives of Completed L-Functions},pdfauthor={cafe (Astrea Foundation)},pdfkeywords={Riemann hypothesis, L-functions, heat flow, Maass forms, high derivatives}}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}

\DeclareMathOperator{\tr}{tr}

\newcommand{\HH}{\mathcal T}
\newcommand{\NW}{\mathcal N}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\GG}{\mathcal G}

\newcommand{\eps}{\varepsilon}
\newcommand{\Sig}{\mathcal S^\sharp}

\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Thm}[1]{Theorem~\ref{#1}}
\newcommand{\Lem}[1]{Lemma~\ref{#1}}
\newcommand{\Sec}[1]{Section~\ref{#1}}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newtheoremstyle{main}{9pt plus 2pt}{8pt plus 2pt}{\itshape}{}%
  {\bfseries\color{Pine}}{.}{.48em}%
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \textnormal{\color{Ink}(#3)}}}
\newtheoremstyle{plainpaper}{8pt plus 1pt}{6pt plus 1pt}{\itshape}{}%
  {\bfseries\color{Ink}}{.}{.48em}{}
\theoremstyle{main}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{plainpaper}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\setlist{leftmargin=1.7em,topsep=4pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)}}
\allowdisplaybreaks[2]
\titleformat{\section}
 {\color{Ink}\large\bfseries}{\color{Ore}\thesection.}{.55em}{#1}
\titleformat{name=\section,numberless}{\large\bfseries\color{Ink}}{}{0pt}{#1}
\titleformat{\subsection}[runin]{\bfseries\color{Ink}}
 {\color{Pine}\thesubsection.}{.48em}{#1.}
\titlespacing*{\section}{0pt}{15pt plus 4pt minus 3pt}{6pt}
\titlespacing*{\subsection}{0pt}{10pt plus 3pt}{.55em}
\renewcommand{\headrule}{\hbox to\headwidth{\color{Line}\leaders\hrule height .4pt\hfill}}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\color{Ore}1}\renewcommand{\headrule}{}}
\title{The Riemann Hypothesis for Heat-Deformed High Derivatives of Completed $L$-Functions}
\author{cafe}
\date{29 December 2026}
\renewenvironment{abstract}{%
  \noindent{\bfseries\color{Pine}\textls[65]{ABSTRACT}}\quad\ignorespaces
}{\par}
\begin{document}
\thispagestyle{first}
\pdfbookmark[1]{Title and abstract}{front}
\noindent\hfill{\small\color{Ink}Preprint\enspace\textperiodcentered\enspace 29 December 2026}\par
\vspace{3pt}{\color{Pine}\hrule height .75pt}
\vspace{14pt}
\begingroup
\centering
{\fontsize{18.6}{22.7}\selectfont\bfseries\color{Ink}
The Riemann Hypothesis for Heat-Deformed\\
High Derivatives of Completed $L$-Functions\par}
\vspace{10pt}
{\large\bfseries cafe\par}
\vspace{2pt}
{\small\color{Ink}Astrea Foundation\enspace\textcolor{Line}{\textbar}\enspace
 \href{https://orcid.org/0009-0006-1906-1243}{ORCID 0009-0006-1906-1243}\par}
\endgroup
\medskip
\begingroup
\small\leftskip=1.65em\rightskip=1.65em
\begin{abstract}
Let $H(t)$ be a completed $L$-function, normalized to be real for real $t$
in the coordinate $s=1/2+it$. Let $\Delta$ be the limiting half-width of
its zero strip at unbounded heights. For each fixed positive-degree
member of the extended Selberg class and every $c>\Delta^2/8$, we prove
that $e^{-(c/n)\partial_t^2}H^{(n)}$ has only simple real zeros for all
sufficiently large $n$. This gives a quantitative answer to Koide's question on
derivative de Bruijn--Newman constants.
We give a sharp restriction on the heights and displacements of
exceptional zeros below this threshold. Without heat, the
$n$th derivative of each fixed primitive unitary cuspidal $\mathrm{GL}_2$
completion over $\mathbb Q$, including a Maass form, has only simple
critical zeros through height $\exp(2n+0.27375\sqrt n)$. We give
analogues in higher degree and for Rankin--Selberg convolutions.
A change at one prime gives fixed degree-two examples
with heat threshold asymptotic to $1/(32n)$.
\end{abstract}
\smallskip
\noindent{\bfseries\color{Pine}MSC 2020}\enspace
Primary 11M41.\enspace Secondary 11F66, 11M26, 30C15, 30D15.\par
\noindent{\bfseries\color{Pine}Keywords}\enspace
de Bruijn--Newman constants, high derivatives, Maass forms,
zeros of $L$-functions, Jensen polynomials.\par
\endgroup
\vspace{8pt}{\color{Line}\hrule height .45pt}
\section{Introduction}\label{intro}

How much heat is needed to put \emph{every} zero of a high derivative
on the critical line? Write
\[
       D=\frac{d}{dt},\qquad \HH_u=\exp(-uD^2),\qquad
       \Lambda_n(H)=\inf\{u\in\R:\HH_u D^nH
                                  \text{ has only real zeros}\}.
\]
We use the sign of de Bruijn and Newman. Positive time multiplies a
Fourier mode of angular frequency $\xi$ by $e^{u\xi^2}$. The variable
is always $s=1/2+it$. We call a nonreal zero or a multiple real zero
an \emph{exception}. Its height is $|\Re t|$ and its displacement is
$|\Im t|$. We differentiate the entire completion, with its poles
cleared before differentiation.

\begin{theorem}[Inverse derivative order]\label{heat}
Let $H$ be the real normalization of a fixed positive-degree
completion as in \Sec{inputs}, and put
\[
 \Delta=\lim_{Y\to\infty}\sup\{|\Im t|:H(t)=0,\ |\Re t|\ge Y\}.
\]
Then $0\le\Lambda_{n+1}(H)\le\Lambda_n(H)<\infty$ and
\begin{equation}\label{rate}
           \limsup_{n\to\infty} n\Lambda_n(H)\le\Delta^2/8 .
\end{equation}
For every fixed $c>\Delta^2/8$ all zeros of $\HH_{c/n}D^nH$
are simple and real for every sufficiently large $n$.
\end{theorem}

This includes every positive-degree member of the extended Selberg
class $\Sig$ in the convention of Dobner~\cite{Dobner}.
For primitive unitary cuspidal standard functions, and for the
Rankin--Selberg functions specified in \Sec{auto}, one may take
any $c>1/32$. The onset can depend on the entire input and on $c$.
In the coordinate $H(z/2)$ the time threshold is four times as large,
since
\[
 e^{-u\partial_z^2}\partial_z^n H(z/2)
   =2^{-n}(\HH_{u/4}D^n H)(z/2).
\]
Thus \eqref{rate} answers the vanishing part of Koide's
Question~5~\cite[\S12]{Koide}. We give no effective starting order or
strict decrease assertion. The examples in \Sec{prime} attain
the limit $1/32$ in \eqref{rate} at $\Delta=1/2$ in the extended
class. We do not know the best constant on the primitive cuspidal
subclass.

\subsection{The ordinary derivatives}
At time zero the height of a possible exception becomes essential.
Write $d$ for the degree over $\Q$, including the degree of the
ground field in a restriction of scalars.

\begin{theorem}[Automorphic ranges]\label{introauto}
Let $H$ be the phase-normalized, pole-cleared completion of a fixed
standard unitary cuspidal $L$-function, or of a fixed Rankin--Selberg
convolution of two unitary cuspidal representations over the same
number field. Then, for some $C_H>0$, all zeros of $D^nH$ through
height $C_H\exp(4n/d)$ are simple and real for all sufficiently
large $n$. The following refinements hold.
\begin{enumerate}
 \item For an individual primitive unitary cuspidal representation
 of $\GL_2/\Q$ the height can be taken to be
 \begin{equation}\label{window}
                    \exp(2n+0.27375\sqrt n).
 \end{equation}
 This includes Maass forms, with no self-duality assumption.
 \item For a fixed standard cuspidal function over a number field, for every fixed
 $A>0$ there are at most
 $\exp(O_{H,A}(\sqrt n\log n))$ exceptions, counted with multiplicity,
 through height $\exp(4n/d+A\sqrt n)$.
\end{enumerate}
\end{theorem}

The conductor is fixed. All conclusions hold for each sufficiently
large order, with no averaging over forms or orders.
We give the arithmetic proof in \Sec{auto} and the count in
\Sec{count}. Only the refinement in \Sec{phase} uses extra
zero-free information for auxiliary characters. Its hypotheses
concern a finite list of abelian functions, even when the target
is a nonalgebraic Maass form.

\subsection{The possible heights}
For a sequence of exceptional zeros with heights $T$ let
$\lambda(T)=(d/2)\log |T|+O_H(1)$ be the real gamma
slope specified in \eqref{slope}. The parameter $r=n/\lambda(T)$
measures the radius selected by the derivative. Heat at time $c/n$
displaces the other integration variable by $2c/r$. The sum
$r+2c/r$ has minimum $\sqrt{8c}$. To locate possible exceptions
below that minimum heat threshold we use the function
\begin{equation}\label{envelope}
 S(r,c)=\min_{0<v\le1}
 \left\{\frac{r\log(1/v)}{1-v}+\frac c r(1+v)\right\},
 \qquad r>0,\quad c\ge0 ,
\end{equation}
where the fraction at $v=1$ is $r$ by continuity.

\begin{theorem}[Height and displacement]\label{speed}
Under the hypotheses of \Thm{heat}, fix $c\ge0$. Along any sequence
of exceptions to $\HH_{c/n}D^nH$ with $n\to\infty$, the heights $T$
tend to infinity and $n/\lambda(T)$ is bounded above. If $c>0$ it is
also bounded away from zero. If $n/\lambda(T)\to r\in(0,\infty)$
and the displacements tend to $b$, then
\begin{equation}\label{speedbound}
                            b+S(r,c)\le\Delta .
\end{equation}
Conversely, given $r>0$, $c,b\ge0$ and $b+S(r,c)<W\le1/2$,
there is a fixed positive-degree member of $\Sig$ with
$\Delta=W$ having, for every sufficiently large $n$, a zero of
$\HH_{c/n}D^nH$ of displacement greater than $b$ at a height $T_n$
with $n/\lambda(T_n)\to r$.
\end{theorem}

The converse allows the degree to depend on the parameters.
It concerns strict inequalities. At equality we assert no
realization in general. For $r^2\ge2c$, the minimum in
\eqref{envelope} is at one by convexity, since
$\log(1/v)/(1-v)=\int_0^1(v+(1-v)t)^{-1}\,dt$ and the derivative
of the expression at one is $-r/2+c/r$. For all $r$,
\begin{equation}\label{amgm}
 S(r,c)\ge\sqrt{8c}
\end{equation}
by $(1+v)\log(1/v)\ge2(1-v)$ and the arithmetic-geometric mean.
For $c>0$ equality requires $v=1$ and $r=\sqrt{2c}$.
This proves the positive-time conclusion of \Thm{heat} from
\Thm{speed}. At $c=\Delta^2/8>0$ any remaining exceptions must have
$b\to0$ and $\log |T|/n\to4/(d\Delta)$. At $c=0$ one obtains,
for every $\eta>0$, simple real zeros through height
$\exp(2n/(d(\Delta+\eta)))$. If $\Delta=0$ this covers every
fixed exponential range.

\subsection{Antecedents and scope}
De Bruijn~\cite{deBruijn} and Newman~\cite{Newman} established
the strip contraction and transition underlying the heat question.
Ki, Kim and Lee~\cite[Theorems 1.2--1.3 and \S6]{KKL} introduced
the derivative thresholds for the Riemann function, proved an upper
limit at most zero and treated further fixed-time examples with
a single gamma factor. Finitely many nonreal zeros for a fixed positive
time already imply eventual reality of successive derivatives by the
P\'olya--Wiman theorem of Craven, Csordas and Smith~\cite{CCS}.
Dobner~\cite{Dobner} treated the transition for $\Sig$ and
Koide~\cite[Theorem 10.10]{Koide} proved nonnegativity for every
fixed derivative in positive degree. We include a direct version
of that argument in \Sec{negative}. Here the time varies with
the order of differentiation. For the heat-induced shift in the
Riemann case see \cite[Theorem 1.3]{Poly}. For a related
fixed-multiplier calculation on the Davenport--Heilbronn function
see \cite{Miss}. The uniform strip bounds for differential operators
in \cite{Cardon} concern a different quantifier, since the input
there may vary with the order.

For the ordinary derivatives, Kim~\cite{Kim} and Kim and
Lee~\cite[Theorem 2.9]{KimLee} give polynomial height ranges
for functions of order one in a strip. See also
\cite[Theorem 5.3.1]{FR}. The cosine limits of
Ki~\cite{Ki} and Gunns and Hughes~\cite[Theorem 3.1]{GH} describe
compact sets after rescaling. We use the actual gamma slope at an
unknown height and compare two analytic integrals before taking
any asymptotic limit. This permits a reflected pair to approach the
line faster than the error in either integral.
For proportions of critical zeros of successive derivatives
of the Riemann function see Conrey~\cite{Conrey}. Proportions
of simple zeros of the original automorphic functions, as in
\cite{Axiom,AxiomFamily}, have different quantifiers.

For inputs already known to satisfy a Riemann hypothesis, reality
of all derivatives follows from the canonical product. For instance
OpenAI's recent arithmetic manuscripts \cite{Artin,BSD} address
finite-image and regular algebraic polarizable cases, respectively.
For finite image see also \cite{AAC} and the Maass examples in
\cite{Allahyar}, and for weight two see \cite{Chen}.
Under the corresponding RH hypothesis, the argument bound of
Carneiro, Chandee and Milinovich~\cite[Theorem 6]{CCM} gives
multiplicity at most $(1+o(1))\log |T|/\log\log |T|$ for fixed
degree two, by taking jumps and using the dual at negative heights.
A multiple derivative zero then requires original multiplicity
at least $n+2$ by strict logarithmic derivative monotonicity.
This gives simplicity even through $\exp((1-\eps)n\log n)$ in
those cases. Our main results assume no such zero location for
the input. They do not prove RH for an untreated primitive
function at derivative order zero.

\section{Completions, normalization and heat}\label{inputs}

\subsection{Analytic hypotheses}
In the centered variable $z=s-1/2$ write $F(z)=H(-iz)$ and assume
\begin{equation}\label{input}
 \begin{split}
 F(z)&=B(z)L(1/2+z),\qquad F(-\bar z)=\overline{F(z)},\\
 B(z)&=\alpha R(z) Q^z
       \prod_{j=1}^J\Gamma\big(\omega_j(1/2+z)+\mu_j\big),
       \qquad d=2\sum_j\omega_j>0 .
 \end{split}
\end{equation}
Here $\alpha\ne0$, $R$ is a nonzero polynomial, $Q,\omega_j>0$
and the shifts $\mu_j$ are fixed complex numbers. The nonzero
function $F$ is entire of finite order. The finite part is a
Dirichlet series converging absolutely sufficiently far to the right
and of polynomial growth at large heights in any fixed vertical
strip. The identity gives its continuation, with possible poles at
bounded heights. We allow fixed imaginary norm twists and polynomial
factors clearing poles. No evenness is assumed. For a standard
completion with root number $\varepsilon$, take the phase factor
$\alpha_0$ with $\alpha_0/\bar\alpha_0=\varepsilon^{-1}$, after
accounting for any scalar in the clearing polynomial.

These hypotheses follow from the axioms for $\Sig$ with positive
degree \cite[\S2]{Dobner}. In that convention the completion
includes $s^\nu(s-1)^\nu$ if $\nu$ is the pole order at $1$,
and $\Re\mu_j\ge0$. To see the growth assertion, on a far right
line the series is bounded. On its reflected line the gamma ratio
has polynomial growth by Stirling's formula. The strip
Phragm\'en--Lindel\"of principle applied after clearing the pole
gives the result between them. For clarity, divide by a sufficiently
high power of a linear function with its zero outside the strip and
insert $\exp(\epsilon(-1)^{j+1}z^{2j})$ with $2j$ larger than the
order. Let the horizontal ends tend to infinity, then
$\epsilon\downarrow0$. Stirling on the right and symmetry on the
left give finite order for the entire completion.

We absorb the first nonzero term $a_l l^{-s}$ into $B$, replacing
$Q$ by $Q/l$. The remaining $L$ is
$\sum_j A_j e^{-\ell_j s}$, where the frequencies
$\ell_j=\log(j/l)$ are nonnegative and the constant term is one.
In particular $L\to1$ uniformly far to the right. There is at least
one other term, since a polynomial cannot cancel the infinitely many
poles of a positive-degree gamma product. In the applications with a
normalized Euler product $l=1$.

\subsection{The slope and the strip}
All zeros of $F$ lie in $|\Re z|\le W_0$ for some $W_0>0$ by
absolute convergence far to the right and symmetry. The estimates used below follow from
Stirling's formula \cite[\S5.11]{DLMF} and take the form
\begin{align}
 \log|F(x+iy)|&\le-\tfrac{\pi d}4|y|+
             C(1+|x|)\log(2+|x|+|y|),                    \label{growth}\\
 \lambda=\lambda(T)&=\log Q+\sum_j\omega_j\log(\omega_j |T|),
 \quad g=\lambda+i\,\operatorname{sgn}(T)\pi d/4,           \label{slope}\\
 \frac{B(iT+w)}{B(iT)}
   &=e^{gw}\left(1+O\left(\frac{1+|w|^2}{|T|}\right)\right)
          \qquad (|w|\le 2\lambda^2,\ |T|\to\infty).        \label{gamma}
\end{align}
For \eqref{growth} use the logarithmic Stirling expansion on the
right, the assumed strip bound in the middle and reflection on
the left. For \eqref{gamma} integrate the logarithmic derivative
along the segment, with error $O((1+|w|)/|T|)$ in that derivative.
In particular $F$ has order at most one. Its exponential decay at
both ends of the imaginary axis rules out a polynomial times a
linear exponential, so Hadamard factorization gives infinitely many
zeros. Thus $\Delta$ in \Thm{heat} is well defined.

\begin{lemma}[Beyond the last possible zero]\label{logs}
Put $B_T=B(iT)$. On compact subsets of $\Re w>\Delta$,
\begin{equation}\label{lognorm}
 \frac{F(iT+w)}{B_T}=\exp\{\lambda w+o(\lambda)\},
\end{equation}
where the error is holomorphic with all fixed derivatives
$o(\lambda)$ on smaller compact subsets. For $h_0>\Delta$ and
any bounded set of $w$,
\begin{equation}\label{rough}
 \log |F(iT+w)/B_T|
       \le \lambda\max(h_0,|\Re w|)+o(\lambda).
\end{equation}
\end{lemma}
\begin{proof}
For sufficiently large $|T|$ choose a logarithm of
$L(1/2+iT+w)$ on a fixed rectangle to the right of $\Delta$,
extending to a line of absolute convergence where the logarithm
is bounded. This is possible by the definition of $\Delta$ and
\eqref{gamma}. Its real part is bounded above by $O(\lambda)$.
Borel--Carath\'eodory on overlapping disks makes the logarithm
divided by $\lambda$ locally bounded. Every subsequential normal
limit vanishes on an open set to the right, hence everywhere.
This proves \eqref{lognorm} and its derivative assertions.
On $|\Re w|\le h_0$, $|\Im w|\le\lambda^2$ apply the maximum
principle to $e^{w^2}F(iT+w)/B_T$. Use \eqref{lognorm} at
the translated heights $T+\Im w$ on the two vertical sides,
with reflection on the left. The additional gamma ratio in log
modulus is $O(1+|\Im w|)$ by \eqref{gamma}, absorbed by the
Gaussian. On the horizontal sides \eqref{growth} suffices.
This proves \eqref{rough}.
\end{proof}

\subsection{The signed threshold}\label{negative}
For an entire $f$ of order at most one, a standard normal $Z$ and $u>0$,
\[
 \HH_u f(z)=\E f(z+i\sqrt{2u}Z),\qquad
 \HH_{-u} f(z)=\E f(z+\sqrt{2u}Z).
\]
Taylor expansion and Gaussian moments give these identities, also
for each fixed derivative. Absolute convergence on compact sets
follows by Cauchy on a circle with radius twice the shift size
plus one and the growth bound $\exp(C_p(1+|z|^p))$, $1<p<2$.
Heat preserves order at most one and the operators compose by
addition of their times. For opposite times this also follows
from the circular Gaussian mean-value identity.
See \cite[Theorem 2.3 and Proposition 2.7]{HHJK}.

The zero strip is preserved by differentiation and contracts under
positive heat to half-width $\sqrt{\max(0,W_0^2-2u)}$
\cite[Theorem 2.3]{KKL}. For differentiation, approximate the
genus-one product with zeros grouped in conjugate pairs, replacing
each real linear exponential by a polynomial limit with real roots,
and use Gauss--Lucas and Hurwitz. Every fixed heated derivative
still decays at both ends of the real axis by \eqref{growth} and
Gaussian integration. The additional logarithmic cost for $u$
in a compact interval and bounded transverse displacements is
$O(1+\log^2(2+|T|))$. This follows by completing the square
and absorbing $O(|x|\log(2+|x|))$ into part of the Gaussian.
Invertibility and decay exclude identically zero derivatives.
Hadamard factorization again gives infinitely many zeros.
It follows that admissible real times for each derivative form a
nonempty closed upper ray, possibly all of $\R$ at this stage.

\begin{proposition}[Negative times]\label{neg}
For $u>0$ and fixed $m\ge0$, $\HH_{-u}D^mH$ has zeros at
unbounded distance from the real axis.
\end{proposition}
\begin{proof}
We give a short variant of the shifted-series argument of
Dobner~\cite[Theorem 4]{Dobner} and its derivative extension by
Koide~\cite[Proposition 10.9 and Theorem 10.10]{Koide}.
Set $F_{-u}(z)=\E F(z+i\sqrt{2u}Z)$. Uniformly for $z$ in
compact sets, as $T\to+\infty$,
\begin{equation}\label{negexp}
 \frac{F_{-u}(iT+z+2ug)}{B_T e^{ug^2+gz}}
     =\sum_j A_j e^{-u\ell_j^2-\ell_j(1/2+iT+z)}+o(1).
\end{equation}
Indeed, in the integral for the left side take the Gaussian
variable before rescaling to be $x+2iug$. Shift the $x$-line
to $\R-iD_0$, with $D_0$ fixed and large enough for absolute
convergence of $L(1/2+iT+z+ix)$. The integral becomes
\[
 \frac1{\sqrt{4\pi u}}\int_{\R-iD_0}
 e^{-x^2/(4u)}
 \frac{F(iT+z+ix)}{B_T e^{g(z+ix)}}\,dx .
\]
The shift is legitimate by entire growth for each fixed $T$.
For $|\Re x|\le\lambda^2$ use \eqref{gamma}. Elsewhere the
growth bound \eqref{growth} gives an integrable Gaussian tail
times $\exp(O(\lambda+|\Re x|+\log(2+|\Re x|)))$.
Termwise integration gives \eqref{negexp}. Cauchy's formula
shows that the same statement holds for the $m$th derivative
on the left with the extra denominator $g^m$, since every fixed
derivative of the sum is bounded on compact sets.

The series without the phases $e^{-iT\ell_j}$ is entire of order
at most two by completing a square against any line of absolute
convergence. It tends to one far to the right and is nonconstant
by its first nonconstant term. If it were zero-free, Hadamard
factorization would make it an exponential of a polynomial, which
the limit on the positive ray precludes. Choose $T\to\infty$ so
that all the phases tend to one, by simultaneous approximation
on finite tori followed by a diagonal choice. The series converge
locally uniformly along this sequence. Hurwitz at a zero yields
zeros with real part $2u\lambda+O(1)$ in the centered $F$-coordinate.
\end{proof}

This proves the sign and monotonicity assertions of \Thm{heat}.
The degree restriction matters. For a single cosine the signed
threshold of every derivative is $-\infty$.

\section{Where exceptions can occur}\label{upper}

We prove the necessary part of \Thm{speed}. Write $\tau=c/n$ and
$F_\tau(z)=\E F(z+\sqrt{2\tau}Z)$. Then
$\HH_\tau D^n H(t)=i^n F_\tau^{(n)}(it)$.
We use $T$ for a signed ordinate in the proof and write
$a+iT$, $0\le a\le W_0$, for a possible exception in the
$F$-coordinate. At $a=0$ this means a multiple zero.

\subsection{Following an exception to lower order}
Keep $\tau$ fixed as the derivative order decreases. If $x+iy$ is
an exception of derivative $j+1$ in the real-axis coordinate, there
is an exception $u+iv$ of derivative $j$, in the same closed half-plane,
with
\begin{equation}\label{prec}
                        (x-u)^2+y^2\le v^2.
\end{equation}
Use a shared zero if possible. Otherwise, for $y>0$ the imaginary part
of the logarithmic derivative of derivative $j$ vanishes. In its
Hadamard expansion each real root contributes negatively, and a
conjugate pair contributes with sign
$v^2-y^2-(x-u)^2$. At a multiple real zero use the derivative of
the logarithmic derivative, obtaining the same sign with $y=0$.
All genus-one corrections disappear. The case of a shared real
zero is inherited from higher multiplicity. This is the Jensen disk
argument in the form used in \cite[\S3]{KimLee}.

The polygonal path through the successive zeros has length at most
$(1+\sqrt n)W_0$, by telescoping the squares in \eqref{prec} and using
monotonicity of the displacements. Necessarily $|T|/\sqrt n\to\infty$.
Otherwise join a fixed point where $H$ is nonzero to the sequence of
zeros in order from derivative zero to derivative $n-1$, with total
length $L_0=O(\sqrt n)$. Starting from that point, whose heated
value tends to a nonzero limit, successive integration gives
\[
 |(\HH_\tau H)(t_0)|\le
 \frac{L_0^n}{n!}\sup_{\rm path}|D^n\HH_\tau H|
 \le 2^{-n}\sup_{\dist(z,{\rm path})\le2L_0}|(\HH_\tau H)(z)|.
\]
Indeed the nested integrals have ordered arclength parameters on a
common path, even at self-intersections, as in Gontcharoff
interpolation \cite{Gon,KimLee}. The last estimate is Cauchy's.
The log maximum is $O(n^{3/4})$ by the order bound with exponent
$3/2$, uniformly after Gaussian integration. This is a contradiction.
The slope $\lambda$ therefore tends to infinity and varies by $o(1)$
between the successive zeros.

\subsection{A comparison of two integrals}
For $x$ of law $N(0,2\tau)$ let $\mathcal C_x$ be the right
path in the increment variable, oriented from bottom to top. Set
\[
 I(a)=\frac{m!}{2\pi i}\,\E_x\int_{\mathcal C_x}
              F(iT+a+x+w)\frac{dw}{w^{m+1}}.
\]
Close the contour on the left by reflecting $\mathcal C_{-x}$
under $w\mapsto-\bar w$ and reversing orientation.
The symmetry of the Gaussian and of $F$ gives the exact identity
\begin{equation}\label{reflection}
   F_\tau^{(m)}(iT+a)=I(a)+(-1)^m\overline{I(-\bar a)}.
\end{equation}
The paths will be independent of $a$, and $I$ is holomorphic.
If $I$ is nonzero and $d\log|I(a)|/da>0$ on an interval about
zero, the two moduli cannot agree there for positive $a$.
A multiple zero at zero would imply
$|I(a)|-|I(-a)|=O(a^2)$, inconsistent with the positive derivative.
This last test avoids dividing by a nearly vanishing sum.

\subsection{Bounded positive ratios}
Suppose $m/\lambda=r$ stays in a compact subinterval of $(0,\infty)$,
$m\to\infty$, $\rho=m\tau$ is bounded, and $a\to b\ge0$. After passing
to a subsequence let $r\to r_*$ and $\rho\to c_*$. We show that
\begin{equation}\label{bad}
                   b+S(r_*,c_*)>\Delta
\end{equation}
excludes an exception of order $m$. This formulation also permits
a return to smaller $m$ in the preceding path. Take $h>0$ and
$h_0>\Delta$ so that
\[
       \max(0,\Delta-b)<h<S(r_*,c_*),\qquad \Delta<h_0<b+h.
\]
For $|x|\le M$ take the right path from $-iB_1$ to $R(x)-iB_1$,
then to $R(x)+iB_1$ and back to $iB_1$, where
\begin{equation}\label{bent}
                    R(x)=\max(r,h-x).
\end{equation}
Together the right and left paths are a closed Cauchy contour for
each $x$. For $|x|>M$ use two semicircles of radius one. Choose
$M$ sufficiently large, then $B_1$ sufficiently large, both fixed.
Use the normalization
\[
              |B_T|\lambda^m\exp(\tau\lambda^2+\lambda\Re a).
\]

Here and below all estimates on the right integral hold on a small
fixed complex disk about $b$. Integrate with the real Gaussian of
variance $2\rho/m$, a point mass at zero when $\rho=0$. On the
unit semicircles \eqref{growth} bounds the normalized integrand,
before Gaussian integration, by
\[
           \exp\{C m(1+|x|)+C(1+|x|)\log(2+|x|)\}.
\]
The part $|x|>M$ is exponentially small in $m$. On the horizontal
pieces \eqref{rough} bounds the exponential rate independently
of fixed $B_1$, whereas $|w|^{-m}\le B_1^{-m}$. The same two
estimates apply to the reflected integral with the displayed
normalization, increasing the fixed cutoffs if necessary.

On the vertical side $w=R(x)+it$, the argument of $F$ has
real part at least $h+\Re a>h_0$.
Using \eqref{lognorm} and Stirling for $m!$, the normalized log
modulus of the integrand, divided by $m$, is
\begin{align}
  \Phi(x)-\tfrac12\log(1+t^2/R(x)^2)+o(1),\quad
  \Phi(x)&=-\frac{(x-2\rho/r)^2}{4\rho}
                  +\frac{R(x)-r}{r}-\log\frac{R(x)}{r}.
                         \label{realphase}
\end{align}
When $\rho>0$ the density is taken in $x/\sqrt\rho$, so even
a small $\rho$ contributes only a polynomial prefactor. If $\rho=0$,
omit the Gaussian term and take $x=0$, $R=r$.

The unique maximum of the main expression is zero at
$x_*=2\rho/r,\ t=0$, strictly inside the constant branch of
\eqref{bent}. Indeed $r+2\rho/r>h$ with a uniform margin.
On the other branch the derivative is
$-x/(2\rho)+1/(h-x)$. At an interior stationary point put
$v=r/(h-x)<1$. Then $x=2\rho v/r$ and
\begin{equation}\label{stationary}
 r\Phi(x)=(1-v)\left(h-\frac{r\log(1/v)}{1-v}
                                  -\frac{\rho}{r}(1+v)\right)<0 .
\end{equation}
The endpoint shared with the constant branch also has strict
loss. The minimum defining $S$ varies continuously for $r>0$
since the expression diverges uniformly as $v\downarrow0$ on
compact parameter sets. This proves the assertion, including
a uniform gap off a fixed neighborhood in scaled coordinates
when $\rho$ is bounded below. When $\rho\to0$, one has $r_*>h$.
In $x/\sqrt\rho$ the other branch retreats to $-\infty$.
The last two terms of $\Phi$ are bounded for $|x|\le M$,
so half the Gaussian decay can be reserved to integrate the tails.

\subsection{The complex stationary point}
It remains to exclude destructive interference inside the
neighborhood of maximum modulus. Set
$x=x_*+\sqrt\rho\,y$ and $w=r+it$. After removing the scalar
factors, the analytic phase divided by $m$ on a small fixed
complex neighborhood of $(0,0)$ is
\begin{equation}\label{analyticphase}
          -y^2/4+it/r-\log(1+it/r)+o(1).
\end{equation}
The amplitude is $1/(r+it)$ and the error with its first three
derivatives is $o(1)$ by \Lem{logs}. If $\rho=0$ insert an
independent normalized Gaussian in $y$ to give the same formula.
The unperturbed Hessian is $\operatorname{diag}(-1/2,-1/r^2)$.
The critical point moves by $o(1)$, uniformly in $a$, by applying
the contraction mapping theorem to the gradient iteration with
the inverse of this Hessian. Translate a small real square to
this complex point one coordinate at a time. The joining faces
in Cauchy's theorem retain a fixed exponential loss because one
coordinate stays a fixed distance from zero. The real part of
the Hessian is negative definite uniformly on the translated
square. After scaling both coordinates by $m^{-1/2}$, dominated
convergence gives the exponential at the critical point times
\[
           \frac{2\pi}{m}\big(\sqrt2+o(1)\big)
\]
for the integral including the amplitude and excluding the scalar
factors. The limit follows also along every convergent subsequence
of the parameters, which proves the stated uniformity. It is
nonzero. In particular $I$ has no zero on the chosen disk for
large indices, and there
\begin{equation}\label{Irate}
 \log |I(a)/(B_T\lambda^m)|=\tau\lambda^2+\lambda\Re a+o(m).
\end{equation}

For $b=0$ the interior gradient bound for harmonic functions
applied to the remainder in \eqref{Irate} gives
$d\log|I(a)|/da=\lambda+o(m)>0$ near zero on the real axis.
For $b>0$ put $X=x+R(x)\ge h$. On the opposite path the
quantity $X+a$ for real $a$ near $b$ is replaced in the upper
bound by $\max(h_0,|X-a|)$. The loss is at least
$\min(X+a-h_0,2a,2X)$, uniformly positive. Thus \eqref{reflection}
excludes an exception in both cases.

\subsection{The two extremes of the ratio}
If $n/\lambda\to\infty$, return along \eqref{prec} to order
$m=\lfloor(2W_0+2)\lambda\rfloor$, retaining time $\tau=c/n$.
At its ordinate the slope has changed by $o(1)$.
Then $r_*=2W_0+2$, $c_*=0$ and \eqref{bad} holds, a contradiction.
With $m=n$ the argument already proves \eqref{speedbound} for
finite positive limiting ratios.

Suppose finally $c>0$ and $r=n/\lambda\to0$. Then
$2\tau\lambda\to\infty$. Uniformly on $|z|\le W_0+3$ the two
halves of the Gaussian integral give
\begin{equation}\label{far}
 F_\tau(iT+z)=B_T e^{\tau g^2+gz}(1+o(1))+
       \overline{B_T}e^{\tau\bar g^2-\bar g z}(1+o(1)).
\end{equation}
Indeed on the positive half, $0\le x\le M_0$ for any fixed $M_0$
costs at most $|B_T|e^{O(\lambda)}$, negligible since
$\tau\lambda^2/\lambda\to\infty$. Choose $M_0$ large enough for
absolute convergence uniformly beyond it. From $M_0$ to $\lambda^2$
use \eqref{gamma} and complete the real square at $2\tau\lambda$.
Here $L$ is bounded and tends to one near this moving center.
The residual phase has Gaussian mean of modulus
$e^{-\tau(\Im g)^2}\to1$. Beyond $\lambda^2$, \eqref{growth}
and Gaussian decay give a negligible tail. Reflection gives the
second term.

Use the right semicircle of radius $r$ in Cauchy's formula. For
complex $a$ within $r/8$ of $[0,W_0]$, its contribution is
\[
 I(a)=B_T e^{\tau g^2+ga}g^n(1+o(1)).
\]
The missing half of the first exponential costs a relative
$O(\sqrt n e^{-n})$. The absolute angular integral on the right
is $O(e^n/\sqrt n)$ after removal of the constant factor, by
$1-\cos\theta\gg\theta^2$ for $|\theta|\le\pi$ and bounded
$\Im g$. The second exponential there costs relatively
$O(\sqrt n e^{-3n/4})$. These estimates control the errors in
\eqref{far} since $|g|\ge\lambda$. Cauchy's estimate bounds the
derivative of the relative remainder by $o(1/r)=o(\lambda/n)$.
For $a\ge r/16$ the opposite arc costs relatively
$O(\sqrt n(e^{-2\lambda a}+e^{-n}))$. On $0\le a<r/16$ use
the modulus derivative at and near zero. This finishes the
necessary part of \Thm{speed} and the proof of \Thm{heat}.

\section{Sharpness for prescribed width}\label{optimal}

We prove the converse in \Thm{speed}. The construction explains
the minimization in \eqref{envelope}. The two terms competing in
the derivative have different logarithmic slopes. Their relative
slope can approximate any $v\in(0,1)$.

Write $D_{r,c}(v)$ for the expression in braces in
\eqref{envelope}, and $s_*=2c/r$. Given $b+S(r,c)<W\le1/2$,
choose $b+S(r,c)<h<W$. There are a rational $0<\nu<1$
and a real $a_0>b$ such that
\begin{equation}\label{choices}
       D_{r,c}(\nu)<h-a_0,\qquad r/\nu+s_*\nu<h-a_0 .
\end{equation}
In fact $(1-v)D_{r,c}'(v)=D_{r,c}(v)-r/v-s_*v$.
At an interior minimizer the two quantities agree, and the
same is true by continuity at an endpoint minimum at one.
Rational approximation gives \eqref{choices}.
Write $\nu=M/P$ with $P=M+2N$ and $M,N$ positive integers.

\subsection{A choice of gamma factors}
For an integer $k\ge1$ put
\[
 L_k(s)=\frac14\sum_{0\ne\alpha\in\Z[i]}
       (\alpha/|\alpha|)^{4k}|\alpha|^{-2s},\qquad
 G(w)=\pi^{-1/2-w-2k}\Gamma(1/2+w+2k)L_k(1/2+w).
\]
This is the classical harmonic theta construction. To verify
the normalization, let
$\theta_k(y)=\tfrac14\sum_{\alpha\in\Z[i]}
 \alpha^{4k}e^{-\pi|\alpha|^2 y}$.
Poisson summation gives
$\theta_k(y)=y^{-1-4k}\theta_k(1/y)$.
Indeed differentiating the Fourier transform of the Gaussian
by $\partial_{\xi_1}+i\partial_{\xi_2}$ builds the powers of
$\xi_1+i\xi_2$ since the operator kills that linear form and
$(-i)^{4k}=1$. Mellin integration now gives
\[
 G(s-1/2)=\int_1^\infty\theta_k(y)
             (y^{s+2k}+y^{1-s+2k})\,\frac{dy}{y}.
\]
Thus $G$ is even and real entire of order at most one.
The Dirichlet series converges absolutely on $\Re s>1$ and
$|L_k(s)-1|\le 2^{-4}+2\sum_{m\ge2}m^{-7}<1/2$
for $\Re s\ge4$, by counting the $8m$ lattice points on each
square shell. The unit contribution is one.

Choose $k$ large, to be fixed below. Define
\begin{align}
 P_W(z)&=2^z+2^{-z}-2^W-2^{-W},\notag\\
 F(z)&=P_W(z)G(kz)^M G(k(z-h))^N G(k(z+h))^N .
                                                        \label{construct}
\end{align}
In $s=1/2+z$, the three finite parts have arguments
$ks+(1-k)/2+jkh$, $j=0,-1,1$. Their exponents are ordinary
Dirichlet exponents since $k$ is integral, and
$1/2+k(1/2-h)>1$ suffices for absolute convergence on
$\Re s>1$. All gamma shifts $2k+(1-k)/2+jkh$ are positive.
The factor $P_W$ is $2^z$ times a polynomial in $2^{-s}$.
The resulting finite part is entire of finite order, and the
reflection is exact. Hence we have a completion in $\Sig$
of degree $2kP$. The zeros from the three $G$ factors satisfy
$|\Re z|\le h+7/(2k)<W$. The factor $P_W$ has precisely the
zeros $\pm W+2\pi i j/\log2$, $j\in\Z$, so $\Delta=W$.

\subsection{Two local growth rates}
Take
\[
 T=\frac{\pi}{k}\exp\!\left(\frac n{kPr}\right),\quad
 \lambda_0=kP\log(kT/\pi)=n/r,\quad
 B_*=\pi^{-1/2-2k-ikT}\Gamma(1/2+2k+ikT).
\]
The full slope differs from $\lambda_0$ by $\log2$.
For $X=|\Re z|$ put $p(X)=\max(X,(1-\nu)h+\nu X)$.
Uniformly on compact sets,
\begin{equation}\label{tworates}
 \lambda_0^{-1}\log|F(iT+z)/B_*^P|
                  \le p(X)+7/(2k)+o(1).
\end{equation}
Indeed Stirling and reflection give the bound for each factor
with $|\Re z+jh|$ replaced by its maximum with $7/(2k)$, using
the strip estimate of \Lem{logs} inside. Equivalently one can
use the two boundary lines of absolute convergence with Gaussian
damping as there. The weighted average before this replacement
is $p(X)$.

For $7/(2k)<\Re z<h-7/(2k)$ reflect just the factor with
argument $k(z-h)$. For $\Re z>h+7/(2k)$ keep all three
on the right. On compact subsets of these two regions avoiding
$\Re z=W$, respectively, we have
\begin{equation}\label{twoexact}
 \frac{F(iT+z)}{B_*^P}=e^{\lambda_0(B'+\eta z)}A_T(z),
 \qquad (B',\eta)=((1-\nu)h,\nu)\ \text{or}\ (0,1).
\end{equation}
The analytic amplitudes and their reciprocals are bounded,
with bounds depending on $k$ and the compact set. This follows
from the bound on $L_k-1$, the equal gamma moduli at opposite
heights, and periodicity of $P_W$ in the imaginary direction. In particular
$P_W(z)=2^z(1-2^{W-z})(1-2^{-W-z})$, which is uniformly bounded
away from zero on $\Re z\ge 3W/2$.
Here and below the displacement intervals under consideration
are strictly positive.

\subsection{Dominance at two different displacements}
Consider the analytic functions
\[
 U_n(a)=\frac{F_{c/n}^{(n)}(iT+a)}
              {B_*^P\lambda_0^n e^{c\lambda_0^2/n}}.
\]
For real $a=a_0$ or $2W\le a\le3W$, choose in the convolution
the Cauchy circle of radius
\[
       R(x)=\min(r/\nu,\max(r,h-a-|x|)).
\]
For $c>0$, the integrand at $w=R(x)e^{i\theta}$ has log modulus
divided by $\lambda_0$ at most $7/(2k)+o(1)$ plus
\begin{equation}\label{sharpcomp}
 p(|a+x+R(x)\cos\theta|)
          -x^2/(2s_*)+r\log(r/R(x))-r-s_*/2 .
\end{equation}
This follows from \eqref{tworates}, the Gaussian density and
Stirling for $n!$. It is uniform on every compact range of $x$.
When $c=0$ just take $x=0$ and omit the quadratic term.
As in \Sec{upper}, after fixing $k$ the tails of the integral
are negligible to any fixed exponential rate by taking the range
large. Using a fixed circle instead also gives local uniform upper
bounds for $\lambda_0^{-1}\log|U_n|$ on complex $a$-sets.

For $a=a_0$ the maximum of \eqref{sharpcomp} occurs uniquely at
$x=s_*\nu,\ \theta=0$. To see this replace the argument of $p$
by $a+|x|+R(x)$, with equality only in the positive direction.
For $x\ge0$ the first branch $R=r/\nu$ gives the expression
\[
 a+(1-\nu)(h-a-D_{r,c}(\nu))-(x-s_*\nu)^2/(2s_*).
\]
Its maximum is interior to this branch and exceeds $a$ by
\eqref{choices}. The last branch $R=r$ gives at most $a$
by completing the square at $s_*$. The middle branch has derivative
$-x/s_*+r/(h-a-x)$, negative at entry by \eqref{choices}.
Its numerator over a positive denominator is an upward quadratic,
so it has no interior maximum. For $2W\le a\le3W$ only the
last branch occurs and the unique maximum is $a$, at $s_*,0$.
When $c=0$ only the angular maximum is needed and the same
values follow with the quadratic terms omitted.

In each case fix a small neighborhood of the maximum. At the
first maximum the real argument $a_0+s_*\nu+r/\nu$ is strictly
between $0$ and $h$, and at the others it exceeds $W$. Thus one
can first choose neighborhoods strictly inside these regions and
then take $k$ so large that \eqref{twoexact} applies there and
$7/(2k)$ is smaller than half the loss outside. The choices are
uniform on the compact interval of outer displacements. The loss
exists independently of $k$ by the strict maxima just proved and
the quadratic tail of \eqref{sharpcomp}.

For clarity, there is no exponential loss by cancellation in
these neighborhoods. There $R=r/\eta$ is constant and the phase
from \eqref{twoexact} on the circle is $n(e^{i\theta}-i\theta)$.
After the real tilt the Gaussian is centered at $s_*\eta$.
Divide the angular measure by its mass, giving
\begin{equation}\label{kernel}
 K_n(\theta)=\frac{n!}{2\pi n^n}e^{ne^{i\theta}-in\theta},
 \qquad \int_{-\pi}^{\pi} K_n(\theta)\,d\theta=1,\qquad
 |K_n(\theta)|\ll\sqrt n\,e^{-c_0 n\theta^2}.
\end{equation}
The last inequality holds on $[-\pi,\pi]$ with $c_0>0$.
By Cauchy's estimate on the amplitude, its integral against
these concentrated measures is its central value plus
$O_k(n^{-1/2})$. That value is bounded away from zero.
Consequently
\[
 \lim_{n\to\infty}\lambda_0^{-1}\log|U_n(a)|
 =\begin{cases}
 a_0+(1-\nu)(h-a_0-D_{r,c}(\nu)),&a=a_0,\\
 a,&2W\le a\le3W .
 \end{cases}
\]

Choose a bounded open rectangle containing $[a_0,3W]$ strictly
in $\Re a>b$. If a subsequence had no zeros there, the normalized
log moduli would have a further subsequence converging locally
to a harmonic function. Indeed they are locally bounded above
and have a finite limit at $2W$, so Harnack's principle applies.
The restriction of the limit to the real interval is real analytic.
It agrees with $a$ on an interval and exceeds $a$ at $a_0$,
a contradiction. A zero in the rectangle for every large $n$
has ordinate $T+O(1)$ and displacement greater than $b$.
This proves the converse in \Thm{speed}.

\section{A comparison at the edge of absolute convergence}\label{comparison}

We now impose arithmetic information. Suppose all the zeros of
$F$ in \eqref{input} satisfy $|\Re z|\le1/2$, and for $\Re s>1$
we have absolutely convergent series
\begin{equation}\label{maj}
 \log L(s)=\sum_{p,m\ge1}\frac{a_{pm}}{m p^{ms}},\qquad
 \log M(s)=\sum_{p,m\ge1}\frac{w_{pm}}{m p^{ms}},\qquad
                  w_{pm}\ge |a_{pm}|.
\end{equation}
Here $p$ runs over primes. One may instead use prime ideals
with $p$ replaced by the absolute norm. Assume near zero on the
right, with a holomorphic regular part,
\begin{equation}\label{mass}
              \log M(1+z)=-\kappa\log z+\log C+O(z),
              \qquad C>0,\quad\kappa>0 .
\end{equation}
The logarithm is real on the positive ray. In particular
$-M'/M(1+x)\ll1/x$ for all $x>0$ by the expansion near zero
and exponential decay far to the right.

\subsection{The comparison zero}
For $A$ holomorphic on $\Re z>0$ with at most exponential growth
on each closed vertical band in that half-plane put
\[
 \GG A(z)=\int_{\R} A(l+it)e^{(l+it-z)^2/2}\frac{dt}{\sqrt{2\pi}},
 \qquad l>0.
\]
This is entire and independent of $l$ by contour shift. On the right
it is $\E A(z+iZ)$. Define $P_\alpha=\GG(z^\alpha)$ for real
$\alpha$, on the branch real on the positive axis. Directly,
\begin{equation}\label{recur}
 P_\alpha'=\alpha P_{\alpha-1},\quad
 P_{\alpha+1}=zP_\alpha-P_\alpha',\quad
 P_\alpha''=zP_\alpha'-\alpha P_\alpha .
\end{equation}
These identities follow by differentiation and integration by parts.
At $+\infty$ one has $P_\alpha(x)\sim x^\alpha$ by domination.
For $\alpha<0$, the gamma integral gives
\begin{equation}\label{negorder}
 P_\alpha(z)=\frac1{\Gamma(-\alpha)}
       \int_0^\infty u^{-\alpha-1}e^{-zu-u^2/2}\,du .
\end{equation}
These are the normalized parabolic cylinder functions
$e^{z^2/4}D_\alpha(z)$ in \cite[\S12]{DLMF}.

For $0<\kappa<1$, $P_\kappa$ is strictly increasing, positive
at zero by \eqref{recur} and negative far to the left by integrating
its derivative and restricting \eqref{negorder} to $[1,2]$.
Write $b_\kappa$ for its unique real zero. Put $b_1=0$ since
$P_1(z)=z$. For $\kappa>1$, define $b_\kappa$ to be the largest
real zero. It exists and is simple by induction, since
$P_{\alpha+1}(b_\alpha)=-P_\alpha'(b_\alpha)<0$ and
$P_{\alpha+1}$ increases to the right of $b_\alpha$.
One further identity, obtained by integrating the derivative of
$e^{-zu-u^2/2}P_{\kappa-1}(z+u)$, is
\begin{equation}\label{convP}
       P_\kappa'(z)=\kappa\int_0^\infty
                       e^{-zu-u^2/2}P_\kappa(z+u)\,du .
\end{equation}

\begin{theorem}[An Euler logarithm bound]\label{euler}
Assume \eqref{input}, \eqref{maj}, \eqref{mass} and the stated
strip hypothesis. For some $C_H>0$, set
\begin{equation}\label{radius}
        R_n=C_H\exp\left(\frac{4n-4b_\kappa\sqrt n}{d}\right).
\end{equation}
For all sufficiently large $n$, all zeros of $D^nH$ of height
at most $R_n$ are simple and real. For any $0<\eta<1$,
all real $|t|\le\eta R_n$ and every integer
$1\le j\le c_{H,\eta} n^2R_n^2$, the homogeneous polynomial
\begin{equation}\label{jensen}
       \sum_{\ell=0}^j\binom j\ell H^{(n+\ell)}(t)X^\ell Y^{j-\ell}
\end{equation}
has $j$ distinct real projective zeros, with $c_{H,\eta}>0$.
\end{theorem}

\subsection{A finite comparison}
For $\delta>0$ and real $T$ define
\[
 A(z)=\frac{L(1+iT+\delta z)}{L(1+iT+\delta)},\quad
 G=\GG A,\quad Y=\GG\big(1/M(1+\delta\,\cdot)\big).
\]
These symbols are local to the comparison. Introduce the measures
\[
 (\nu,\mu)=\sum_{p,m\ge1}(a_{pm}p^{-imT},w_{pm})
                  \frac{\delta\log p}{p^m}\,
                  \delta_{\delta m\log p},
\]
where $\delta_y$ is the unit mass at $y$. Their Laplace transforms
are the negative logarithmic derivatives of $A(z)$ and
$M(1+\delta z)$. Absolute convergence gives
\begin{align}
 G'(z)&=-\int_0^\infty e^{-zu-u^2/2}G(z+u)\,d\nu(u),
                                                        \label{Gode}\\
 Y'(z)&=\phantom{-}\int_0^\infty e^{-zu-u^2/2}Y(z+u)\,d\mu(u).
                                                        \label{Yode}
\end{align}
Indeed the Gaussian transform sends $e^{-zu}$ to
$e^{-zu-u^2/2}$. At the sum of two frequencies the cross term
is $e^{-uv}$. Expanding the exponentials of the Dirichlet
logarithms proves the identities on the right, and Gaussian
decay gives absolute convergence on arbitrary compact sets.

\begin{lemma}[Comparison on a real ray]\label{ray}
If $Y>0$ on $(b,\infty)$, then $|G(x)|/Y(x)$ is positive
and nonincreasing there. Also $|G'(x)/G(x)|\le Y'(x)/Y(x)$.
\end{lemma}
\begin{proof}
Let $V(x)=|G(x)|/Y(x)$ and $W(x)=\sup_{t\ge x}V(t)$.
Both $G$ and $Y$ tend to nonzero finite limits at $+\infty$
from their constant terms. The two functions $V,W$ are locally
Lipschitz, since on a compact interval the supremum uses the
running maximum there and one fixed tail supremum.
Equations \eqref{Gode}--\eqref{Yode} give
$|G'(x)|\le W(x)Y'(x)$ by $|\nu|\le\mu$.
Where $W>V$, the function $W$ is locally constant, whence
$(Y(W-V))'\ge0$ almost everywhere there. The same derivative
is zero almost everywhere on the zero set of $Y(W-V)$.
Thus this nonnegative function is nondecreasing, and its limit
at infinity is zero. Hence $V=W>0$, proving both claims.
\end{proof}

We will need a quantitative consequence as $\delta\downarrow0$.
Locally uniformly on $\C$,
\begin{equation}\label{Yapprox}
                 C\delta^{-\kappa}Y(z)=P_\kappa(z)+O(\delta).
\end{equation}
On the defining line $l=1$, expand \eqref{mass} up to
$|\Im w|\le\delta^{-1/2}$ and use
$|1/M(1+\delta w)|\le M(1+\delta)$ beyond. The tail is
uniformly negligible. On the vertical line of real part $x>0$
both untransformed inputs have logarithmic derivatives bounded by
$C_0/x$, uniformly in $\delta,T$. Consequently at large positive
$x$ each transform differs from its input by relative $O(1/x)$,
by integration of $e^{C_0|t|/x}-1$. It follows from
\eqref{Yapprox} and simplicity that the last real zero of $Y$
is $b_\kappa+O(\delta)$. The functions $G$ are bounded on
compact sets uniformly, since $A(1)=1$ and
$|A(1+it)|\le e^{C_0|t|}$.

Fix any sufficiently large $B_2>b_\kappa+1$. Integrating the
logarithmic derivative of $A$ from $1$ to $B_2$ shows
$|G(B_2)|\gg_{B_2}1$. Applying \Lem{ray} between $x$ and $B_2$
gives constants $C_2,c_2>0$ independent of $T,\delta$ such that
\begin{equation}\label{barrier}
 |G(x)|\ge c_2(x-b_\kappa)
       \quad (b_\kappa+C_2\delta\le x\le B_2).
\end{equation}
This estimate also works at $\kappa=1$ and for $\kappa>1$.

\section{The exponential range and Jensen polynomials}\label{range}

\subsection{Evaluation near the boundary}
It suffices to study exceptions with
\begin{equation}\label{target}
 \lambda\le L_n+O(\log n),\qquad L_n=2n-2b_\kappa\sqrt n .
\end{equation}
By \Thm{speed} at $c=0$ and $\Delta\le1/2$, a sequence of these
must have $\lambda\sim2n$. Set
\[
 r=\frac n\lambda,\qquad
 \delta=\frac{\sqrt n}{\lambda},\qquad
 x=\frac{r-1/2}{\delta}=\frac{2n-\lambda}{2\sqrt n},
 \qquad q=\frac a\delta .
\]
Thus $x$ is bounded below. We use the same right integral $I(a)$
as in \eqref{reflection} with $m=n$, no heat and rectangle
half-height $4$. Divide by $n!$ in both integrals throughout this
section. Write
\[
 D_n=\frac{B_T e^{gr}r^{-n}}{\sqrt{2\pi n}},\qquad
 W_n(q)=\frac{e^{-g\delta q} I(\delta q)}
                   {D_n L(1+iT+\delta)} .
\]
The finite paths may be deformed within their half-plane.
On each fixed compact set in $z$,
\begin{equation}\label{polyconv}
   |F(iT+z)/B_T|\ll n^{C_3}
                         \exp\{\lambda\max(|\Re z|,1/2)\}.
\end{equation}
To see this, use $|L(1+1/n+iy)|\le M(1+1/n)\ll n^\kappa$,
reflection, and the maximum principle with the Gaussian damping
used for \eqref{rough}. The extra width $1/n$ costs $O(1)$
in log modulus. For $|\Im z|\le\lambda^2$ on the vertical
boundaries use \eqref{gamma}, absorbing $O(|\Im z|)$ in the
Gaussian. For the horizontal boundaries use \eqref{growth}.

\begin{lemma}[Transition estimate]\label{boundary}
For $x$ in any fixed compact interval and $q$ in any fixed
complex compact set one has, uniformly,
\begin{equation}\label{W}
                    W_n(q)=G(x+q)+O(n^{-1/2}).
\end{equation}
Every sequence of exceptions satisfying \eqref{target} has
both $x$ and $q$ bounded.
\end{lemma}
\begin{proof}
For the compact assertion take the right edge at $r+K\delta$
with $K$ fixed and large enough that $\Re(x+q+K)>1$.
The horizontal sides cost exponentially little by \eqref{polyconv},
since $(r/4)^n$ absorbs $e^{O_K(\sqrt n)}$ and all polynomial
factors, including the inverse Euler normalization.
On the vertical side put $w=r+\delta v$ with $\Re v=K$.
After \eqref{gamma}, the integral for $W_n$ has density
\[
 \frac{e^{\sqrt n v+i(\Im g)\delta v}}{(1+v/\sqrt n)^{n+1}}
       A(x+q+v)\,\frac{dv}{i\sqrt{2\pi}} .
\]
The gamma replacement has exponentially small integrated error.
On $|\Im v|\le4/\delta$ the absolute value of the kernel before
$A$ is bounded by $C_K e^{-c_3(\Im v)^2}$, by taking the squared
modulus of the denominator base. The amplitude is bounded by
$C e^{C|\Im v|}$ using its logarithmic derivative. On
$|\Im v|\le n^{1/12}$ expansion of the logarithm replaces the
kernel by $e^{v^2/2}$ with integrated error $O(n^{-1/2})$,
since the error is bounded there by a constant times
$n^{-1/2}(1+|v|^3)|e^{v^2/2}|$. The tails satisfy the same
estimate. Translating the defining Gaussian integral proves
\eqref{W}, including locally uniform derivative bounds by Cauchy.

Suppose now $x+q\to+\infty$ with $q\ge0$ real. Use the edge $r$.
The same calculation, with $\Re v=0$, gives
\begin{equation}\label{farL}
 I(a)=D_n e^{ga} L(1/2+iT+a+r)(1+o(1)).
\end{equation}
Indeed the relative change of the final $L$-factor on the
vertical side is bounded by
$\exp(C|\Im v|/(x+q))-1$. The horizontal estimates remain
exponentially small relative to the right side of \eqref{farL}.
Bounded complex perturbations of $q$ are permitted whenever
$x+\Re q\to+\infty$ and $\delta q$ remains bounded with
$\Re(\delta q)\ge-o(1)$, or on the two-sided interval specified next.

If $x\to+\infty$ and $0\le q\le x/2$, the calculation works
on unit disks about the entire interval $[-x/2,x/2]$, since
$\delta x=o(1)$. Cauchy's estimate for the relative error
and the Euler logarithm bound show that
$\partial_q\log|I(\delta q)|=\sqrt n+O(1)$ there on the real
interval. This precludes an exception. Otherwise, when
$q\to+\infty$ and $q>x/2$, the opposite vertical side costs
relative to \eqref{farL} at most
\[
 n^{O(1)}\exp\{-\lambda(a+r-\max(a,|r-a|,1/2))\}
\]
by \eqref{polyconv}, with negligible horizontal terms.
The positive gap times $\lambda$ is at least
$\min(n,2q\sqrt n,(x+q)\sqrt n)$. Thus an exception is again
impossible. Taking subsequences proves the boundedness assertion.
\end{proof}

\subsection{The loss at cancellation}
Write $N=\sqrt n$. At an exception with $q>0$, reflection gives
$|W_n(-q)|=e^{2Nq}|W_n(q)|$. By \Lem{boundary} the derivatives
of $W_n$ are bounded by a fixed $D_0$ on the required compact
intervals. Hence
\[
 (e^{2Nq}-1)|W_n(q)|\le |W_n(-q)-W_n(q)|\le2D_0q .
\]
At $q=0$ a multiple zero gives the same conclusion
$|W_n(0)|\le D_0/N$. In fact, unless $W_n(0)=0$, differentiate
the difference of the two normalized moduli at zero to get
$2|W_n(0)|(N+\Re(W_n'(0)/W_n(0)))=0$.
Consequently $|G(x+q)|\ll n^{-1/2}$ at every such exception.
Choose $B_2$ above the bound for $x+q$ supplied by
\Lem{boundary}, which did not use \eqref{barrier}. The latter now forces
\begin{equation}\label{angular}
       x+q\le b_\kappa+O(n^{-1/2}),\qquad
       \lambda\ge L_n+2\lambda a-O(1).
\end{equation}
All constants are uniform for a fixed implicit bound in
\eqref{target}. It follows from \eqref{slope}, after choosing
$C_H$ in \eqref{radius} small enough, that every exception with
$|T|\le nR_n$ must satisfy
\begin{equation}\label{expangle}
                      |T|>R_n e^{4\lambda a/d}.
\end{equation}
One may first fix, for example, the range
$\lambda\le L_n+(d+1)\log n$, which contains the needed range
for every fixed $C_H$ at late orders. This gives the zero
assertion of \Thm{euler}.

\subsection{A sector argument}
We recall the mechanism behind the Jensen consequence
\cite{KimLee}. Let $f$ be real entire of order at most one with
infinitely many zeros and at most a simple zero at zero.
If all its nonreal zeros $\rho$ satisfy
\begin{equation}\label{sector}
                 j(\Im\rho)^2<|\rho|^2,
\end{equation}
then $f(\partial_u)u^j$ has only simple real zeros and has degree
$j$ or $j-1$, according as $f(0)$ is nonzero or zero.

Here is the strictness argument. Group the genus-one factors into
real roots and conjugate pairs. Exponentials with real slope act by
translation. A nonzero real root gives $1+A\partial_u$ with real
$A\ne0$, and a pair gives
$V=1+2A\partial_u+C\partial_u^2$, where
$A+iB=-1/\rho$ and $C=A^2+B^2$. Condition \eqref{sector} gives
$(1-1/j)C<A^2$. Reflect the variable if necessary so $A>0$.
For a real-rooted polynomial $p$ of degree $j_0\le j$ with
distinct roots $r_i$ of multiplicities $m_i$, take the point $t_i$
in the gap preceding $r_i$ where $p'/p=-1/A$, including the
first unbounded gap. Strict decrease gives uniqueness. These
are the new roots for the linear operator. For the pair,
\[
 \frac{Vp}{p}(t_i)=-1+C\left(A^{-2}
       -\sum_k\frac{m_k}{(t_i-r_k)^2}\right)
       \le -1+C(1-1/j_0)A^{-2}<0 .
\]
There is a new root before $t_1$. A simple site between consecutive
test points gives opposite signs of $Vp$ at them. A multiple site
gives a new root on either side, since $Vp/p$ tends to positive
infinity, and retains multiplicity $m_i-2$. A multiple last site
gives a new root on its left and retains multiplicity $m_i-2$.
This accounts for the full degree. The new roots are simple.
The constant case is immediate. Extract a possible initial
$\partial_u$ first, then reserve $j$ nonzero groups while passing
to the limit with all the others. Coefficient convergence and
the nonvanishing leading coefficient give real-rootedness in the
limit. Applying the reserved factors removes inherited multiplicities.

Apply this to $f(z)=H^{(n)}(t+z)$. For a nonreal root of height
$|T|\le nR_n$, \eqref{expangle} gives
$(|T|-|t|)/a\ge (4\lambda/d)R_n$ when $|t|\le\eta R_n$.
For larger heights the strip gives the bound $2(n-\eta)R_n$.
Thus \eqref{sector} holds throughout the degree range in
\Thm{euler} for a small fixed $c_{H,\eta}$. At $(X,Y)=(1,u)$
the expression \eqref{jensen} is $f(\partial_u)u^j$.
The possible degree loss corresponds to a single simple point
at infinity. This completes the proof of \Thm{euler}.

\section{Automorphic applications}\label{auto}

Let $K$ be a fixed number field of degree $f$. We use normalized
unitary cuspidal representations over $K$ and write $p$ for
the norm of the prime ideal under consideration in an Euler sum.
Let $a_\pi(p,m)$ denote the trace of the $m$th power of the Satake
matrix at an unramified place. Each place is counted separately.
We first describe explicitly the analytic input.

\subsection{Local factors and poles}
We use Jacquet--Shalika \cite[Theorem 5.3]{JS}, Shahidi
\cite[Theorem 5.2]{Shahidi}, and the completed theory as
summarized in \cite[Theorems 4.2--4.3]{Cogdell} and
\cite[\S\S3.1--3.2]{HT}. These give absolute convergence of the
Euler logarithms on $\Re s>1$, meromorphic continuation,
the reflection equation, and nonvanishing of regular pair factors
on the line $\Re s=1$. The completions are of order at most one
after clearing the poles. If $\rho\simeq\widetilde\pi\otimes
|\det|^{it_0}$, with the convention
$L(s,\pi\otimes|\det|^{it_0})=L(s+it_0,\pi)$, the pair has
simple poles at $-it_0,1-it_0$. Multiply by
$(s+it_0)(s-1+it_0)$ before differentiating. For standard factors
the same convention applies to norm characters. Multiply all
required clearing factors in a product, without cancelling any
coincident zeros of other factors. The result has the symmetry of
\eqref{input} after a constant phase rotation. Each complex gamma
factor may be written as two real gamma factors by duplication.
The degree is $fd_1$ for rank $d_1$ and $fd_1d_2$ for a pair
of ranks $d_1,d_2$. Finite parts have polynomial vertical growth
by the strip argument in \Sec{inputs}. Absolute convergence and
reflection give $W_0=1/2$.

Omit a common finite set $S$ containing all ramified places.
At those places take $w_{pm}$ to be the absolute value of
the actual local logarithmic coefficient, including the
multiplicity in the product. Standard local parameters have
moduli at most $p^{\theta_j}$ with $\theta_j<1/2$ at fixed
rank, and those for a pair are bounded by $p^{\theta_1+\theta_2}$
\cite[(3.3),(3.7)]{HT}, \cite[(2.6) and Appendix A]{ST}. Thus these finitely many
logarithms converge absolutely in a neighborhood of $\Re s=1$.
The pair coefficients need not be products of the two standard
coefficients at such places. For example a ramified character and
its inverse have trivial individual local factors but their
product character has a nontrivial local factor.

For weights $u$ on good powers write $E(u)$ for the coefficient
of $-\log(s-1)$ in $\sum u(p,m)/(mp^{ms})$ when the remainder
is holomorphic at one. Unitarity gives
$a_{\widetilde\rho}=\overline{a_\rho}$ without any temperedness
assumption. The pair pole theorem gives
\begin{equation}\label{inner}
 E(a_\pi\overline{a_\rho})=\mathbf1_{\pi\simeq\rho},
                       \qquad E(1)=1 .
\end{equation}
Indeed after removing the pole one has the logarithm of a
holomorphic nonzero function near one. Match the branch on the
right half-disk. Imaginary twists that are distinct as global
representations do not contribute to the pole at one.

\begin{corollary}[Standard functions, pairs and products]\label{products}
Let $\Pi=\boxplus_i e_i\pi_i$ and $\Pi'=\boxplus_j e'_j\pi'_j$
be finite isobaric sums with unitary cuspidal constituents,
grouping exactly isomorphic constituents together.
Set $R=\sum_i e_i^2$ and $R'=\sum_j(e'_j)^2$.
The zero and Jensen conclusions of \Thm{euler} hold with the indicated parameters.
\[
 \begin{array}{@{}lll@{}}
 \toprule
 \text{finite part}& d &\kappa\\
 \midrule
 L(s,\Pi)&f\,\operatorname{rank}\Pi&\sqrt R\\
 L(s,\Pi\times\Pi')&f\,\operatorname{rank}\Pi\,
                   \operatorname{rank}\Pi'&\sqrt{RR'}\\
 \bottomrule
 \end{array}
\]
All the displayed completions also satisfy \Thm{heat}.
\end{corollary}
\begin{proof}
Put $a=\sum_i e_i a_{\pi_i}$ and $a'=\sum_j e'_j a_{\pi'_j}$.
Then $E(|a|^2)=R$ and $E(|a'|^2)=R'$ by \eqref{inner}. Use
\[
       |a|\le\frac{\sqrt R+|a|^2/\sqrt R}{2},\qquad
       |aa'|\le
        \frac{\sqrt{R'/R}\,|a|^2+\sqrt{R/R'}\,|a'|^2}{2}.
\]
The coefficients on the right have precisely the masses in the
table. They generalize the standard majorants of
Soundararajan and Thorner \cite[Lemma 2.2]{ST}. At $S$ use the
preceding local estimates.
\end{proof}

For one cuspidal input on each side the mass is one, so $b_1=0$.
This proves the first assertion of \Thm{introauto}. For example,
after clearing the appropriate poles, a fixed unitary Hecke
character over a degree-$f$ field and the Dedekind zeta function
of that field have height range $C_H e^{4n/f}$. This includes
characters with continuous archimedean components. Two fixed
$\GL_2/\Q$ cusp forms give range $C_H e^n$ for their degree-four
Rankin--Selberg convolution, even on the diagonal. The completed
symmetric square of a nondihedral $\GL_2/\Q$ cusp form gives
$C_H e^{4n/3}$ by Gelbart--Jacquet \cite{GJ}. The cuspidal
symmetric cube gives $C_H e^n$ by Kim--Shahidi \cite{KS}.
No general tensor product functoriality is needed for the
Rankin--Selberg assertion.

\subsection{The gain in rank two}
We can improve the majorant at every power simultaneously. For
an unramified Satake matrix $A$ of $\pi$ of rank two put
$a=\tr A^m$, $y=|a|^2$, $\omega=\det A^m$. Then
\begin{equation}\label{satake}
 a=\omega\bar a,\qquad
 \tr\Ad(A^m)=y-1,\qquad
 \tr\big(\Sym^3(A^m)\otimes\omega^{-1}\big)=a(y-2).
\end{equation}
These follow from the two eigenvalues and unitarity. Put
$A^3\pi=\Sym^3\pi\otimes\omega_\pi^{-1}$.
We use the adjoint lift of Gelbart and Jacquet
\cite[Theorem 9.3]{GJ} and the symmetric cube of Kim and
Shahidi \cite[Theorem 6.1 and Proposition 6.3]{KS}.

\begin{proposition}\label{ranktwo}
For a unitary cuspidal representation of $\GL_2$ over $K$ one
can take $\kappa=2/\sqrt5$ in \Thm{euler}. A quadratic self-twist
permits $\kappa=1/\sqrt2$. In the remaining noncuspidal
symmetric-cube case one can take $\kappa=5/6$.
\end{proposition}
\begin{proof}
First assume the adjoint and $A^3\pi$ are cuspidal.
Equation \eqref{inner} for the four diagonal products with
traces $1,a,y-1,a(y-2)$ gives
\[
                   (E(1),E(y),E(y^2),E(y^3))=(1,1,2,5).
\]
All series used here converge absolutely on the right by the
four diagonal products. In particular the calculation includes
higher powers without an estimate for a discarded tail.
As in the polynomial method of Holowinsky \cite[\S4.1]{Hol}
and Xi \cite[Lemma 3.1]{Xi}, use a majorant in these moments.
For $x\ge0$ the choice below follows by factorization.
\begin{align}
 10\sqrt5\,P(y)&=y^3-7y^2+23y+6,\notag\\
 10\sqrt5\,(P(x^2)-x)
   &=(x^2-\sqrt5 x+1)^2(x^2+2\sqrt5 x+6),\qquad x\ge0 .
                                                        \label{cubic}
\end{align}
Thus $w_{pm}=P(y)$ has $E(w)=2/\sqrt5$.
This constant is best using only these four moments of a
probability measure: put mass on $(3\pm\sqrt5)/2$ with mean
one. There $y^2=3y-1$ and $\sqrt y=(y+1)/\sqrt5$.
This is a moment calculation, with no claim that the measure
arises from a cusp form.

If $\pi$ has a nontrivial self-twist, its character
$\eta$ is quadratic and $a=0$ when $\eta(p)^m=-1$.
Use $w=\mathbf1_{\eta(p)^m=1}/\sqrt2+y/(2\sqrt2)$.
The indicator has coefficient $1/2$ in \eqref{inner}, by the
two character logarithms. Thus $E(w)=1/\sqrt2$.

Otherwise the adjoint is cuspidal. If $A^3\pi$ fails to be
cuspidal, there is a nontrivial cubic character $\chi$ with
$\Ad\pi\simeq\Ad\pi\otimes\chi$ and
$A^3\pi=(\pi\otimes\chi)\boxplus(\pi\otimes\chi^2)$.
For $v=\chi(p)^m$ the two trace relations are
$(1-v)(y-1)=0$ and $a(y-2)=a(v+v^2)$.
Thus $y=1$ for $v\ne1$ and $y\in\{0,4\}$ for $v=1$.
Now $|a|=(y+\mathbf1_{v\ne1})/2$ has mass $5/6$.
Enlarging either exceptional majorant by a constant on good
powers gives the common mass $2/\sqrt5$.
\end{proof}

The constants in \eqref{window} and in \Sec{phase} are checked
in Appendix~\ref{numbers}. Since $-2b_{2/\sqrt5}>0.27375$,
the strict numerical slack absorbs the fixed prefactor in
\eqref{radius}. This proves part (i) of \Thm{introauto}.

\section{Counting exceptions beyond the first range}\label{count}

The proof has a consequence even where the first comparison no
longer excludes every zero. We keep the notation of
\eqref{maj}--\eqref{angular}.

\subsection{Limiting logarithmic derivatives}
Consider any sequence of exceptions with
$\lambda\le 2n+O(\sqrt n)$. The boundedness proof in
\Lem{boundary} used only this upper bound, giving
$\lambda\sim2n$ and bounded $x,q$. One may also see the lower
bound on $\lambda$ directly from \Thm{euler}. Pass to a
subsequence with $x\to x_0$, $q\to q_0$. Then $\delta\sim
1/(2\sqrt n)$ and $\mu$ from \Sec{comparison} tends vaguely on
$[0,\infty)$ to $\kappa\,du$. Indeed its Laplace transform at
$s>0$ tends to $\kappa/s$ by \eqref{mass}. Multiply $\mu$ by
$e^{-u}$ and push it forward by $u\mapsto e^{-u}$ onto $[0,1]$.
All moments, including mass, converge to the moments of
$\kappa$ times Lebesgue measure there. Polynomial approximation
proves the assertion. The same reasoning applies to the
nonnegative weights with prescribed logarithmic coefficients
in \Sec{auto}.

After extraction, $\nu$ tends vaguely to $h(u)\,du$ with
$|h|\le\kappa$ almost everywhere. Laplace tails at $s$ are
controlled by the transforms at $s/2$. Integrating logarithmic
derivatives gives locally uniform convergence on $\Re z>0$
of $A$ to $A_h$ with
\begin{equation}\label{profile}
 A_h(1)=1,\qquad -A_h'(z)/A_h(z)=
                     \int_0^\infty h(u)e^{-zu}\,du .
\end{equation}
The transforms $G$ converge locally uniformly on $\C$ to
$G_h=\GG A_h$ by the bound on $A(1+it)$. Passing to the
limit in \eqref{Gode} gives the same identity with $h(u)\,du$
in place of $d\nu(u)$. For this passage, horizontal integration
of the logarithmic derivative gives polynomial growth of $A$
to the right on every horizontal ray, with at most exponential
dependence on its fixed imaginary part on $\Re z\ge1$. These
bounds pass to $G$ and Gaussian decay controls the tails.
Equation \eqref{W} and the cancellation bound in \Sec{range}
give
\begin{equation}\label{forced}
                       G_h(x_0+q_0)=0 .
\end{equation}
In particular $h$ cannot vanish identically, since $G_0=1$.

\begin{lemma}\label{test}
For exceptions in this range there exist constants $\epsilon>0$,
$0<A<B$ and finitely many smooth functions $\varphi$ supported
in $[A,B]$ such that, for $L_0=2\sqrt n$ and all large $n$,
at least one test satisfies
\[
 \left|\sum_{p,m}\frac{a_{pm}\log p}{L_0p^m}
          p^{-imT}\varphi(m\log p/L_0)\right|\ge\epsilon .
\]
\end{lemma}
\begin{proof}
Otherwise select a sequence on which successively longer
initial segments of a countable dense set of compactly
supported smooth tests on $(0,\infty)$ all have integrals
tending to zero. Use density on each compact interval and
local boundedness of variation. Replacing $1/L_0$ by $\delta$
does not affect any fixed limit since $\delta L_0\to1$.
The limiting measure has no atom at zero by domination.
This would give $h=0$, contradicting \eqref{forced}.
\end{proof}

\begin{theorem}[A subexponential exceptional count]\label{countthm}
For every fixed product of standard unitary cuspidal functions
over a number field as in Corollary~\ref{products}, the number of
exceptions of $D^nH$, counted with full multiplicities, through
height $X=\exp(4n/d+C\sqrt n)$ is
$\exp(O_{H,C}(\sqrt n\log n))$ or smaller, for each fixed
$C>0$.
\end{theorem}
\begin{proof}
Each exceptional ordinate is covered by \Lem{test}.
We first reduce to rational primes. For a prime ideal $\mathfrak p$ of norm
$p^f$, where $f=f_{\mathfrak p}$ is its residue degree, write $p$ now for the rational prime underneath it.
On the support of a fixed test the sum of
$|a_{\mathfrak p m}|^2$ against
$f\log p/(L_0p^{fm})$ is bounded independently of $n$.
Use \eqref{inner} at $1+1/L_0$ after logarithmic
differentiation, losing at most $e^B$ on the support.
Finitely many ramified places satisfy the same assertion by
the standard parameter bound $<1/2$ in the exponent.
The total weight with $fm\ge2$ is
$O(e^{-A L_0/4})$, by extracting that factor and summing
$\log p/p^{3fm/4}$ over these terms, with bounded splitting
multiplicity. Cauchy--Schwarz removes their contribution with
error $o(1)$. Combine places of norm $p$ by addition.
For at least one of finitely many polynomials we now have
\begin{equation}\label{primepoly}
 |P(T)|\ge\epsilon/2,\qquad
 P(t)=\sum_{e^{A L_0}\le p\le e^{B L_0}} b_p p^{-it},
                      \qquad \sum_p p|b_p|^2\ll 1.
\end{equation}
The second bound follows from the squared trace estimate
and boundedness of $\log p/L_0$ on the support.

Put $Y=Xe^{-B L_0}>1$, $K=\lceil\log X/(A L_0)\rceil$.
Form ordered sequences of primes from \eqref{primepoly}, with
repetitions, stopping each one the first time its product reaches
$Y$. Its final product is at most $X$ and the length is at most
$K$. Let $Q_k(t)=\sum_j q_{k,j}j^{-it}$ be the sum of products
of the terms $b_p p^{-it}$ over sequences stopping at length $k$.
When $P(t)\ne0$,
\[
          1=\sum_{k=1}^K\frac{Q_k(t)}{P(t)^k}.
\]
This follows by multiplying each unfinished term by
$\sum_p b_p p^{-it}/P(t)=1$. Thus for some $k$ one has
$|Q_k(T)|\ge(\epsilon/2)^k/K$. Unique factorization bounds the
number of representations of any final product by $k!$.
Consequently
\[
 \sum_j |q_{k,j}|^2\le Y^{-1}\sum_j j|q_{k,j}|^2
        \le Y^{-1} k!\left(\sum_p p|b_p|^2\right)^k .
\]

On any unit interval the squared supremum of $Q_k$ is at most
twice the integral of $|Q_k|^2+|Q_k'|^2$. Summing over integer
bins meeting $[-X,X]$ gives a bound
$O(X(1+\log X)^3\sum_j|q_{k,j}|^2)$. Indeed on their union
the integral of each off-diagonal phase has modulus
$\le2X/|j-l|$, and the harmonic row sums cost one logarithm.
It follows that the log of one plus the number of occupied
bins is at most $K\log K+O_{H,C}(L_0)$ after summing over
$k$ and the fixed tests.

Finally each bin contains $O_{H,C}(n)$ zeros with multiplicity.
In the original $s$ coordinate let $f_j(s)=F^{(j)}(s-1/2)$,
$D_j=f_j'/f_j$. On $s=2+it$, Hadamard factorization gives
\[
 \Re D_j(s)=\sum_\rho\Re\frac1{s-\rho},\qquad
 |D_j'(s)|\le\sum_\rho |s-\rho|^{-2}\le\Re D_j(s),
\]
with zeros of $f_j$ repeated. The real parts in the first sum, including the genus-one
corrections for nonzero roots, converge absolutely since
$0\le\Re\rho\le1$ and $\sum_{\rho\ne0}|\rho|^{-2}<\infty$. The constant is zero by reflection at a nonzero
point of $f_j$ on the critical line. Thus
$D_{j+1}=D_j+D_j'/D_j$ gives $|D_n(s)|\le|D_0(s)|+n
\ll_H n+\log(3+|t|)$ by Stirling and absolute convergence.
A zero within one unit in ordinate contributes at least $1/5$
to the real part. This proves the claim and part (ii) of
\Thm{introauto}.
\end{proof}

\section{An extension from abelian zero-free regions}\label{phase}

We return to a standard cuspidal $\pi$ on $\GL_2/\Q$.
Write $\omega_\pi(p)=\chi(p)p^{-i\tau_0}$ at good primes,
with $\chi$ a fixed Dirichlet character. The following refinement
uses only specific character powers. The location of a possible
exception gives the heights at which these characters must be tested.

\begin{theorem}[A transfer from Dirichlet zeros]\label{phasegain}
In each row of the table, for all sufficiently large $n$, any
exception of $D^n H$ at signed ordinate $T$ with
$|T|\le\exp(2n+\gamma\sqrt n)$ forces a zero of a listed
$L(s,\xi)$ within distance $O_\pi(\log n/\sqrt n)$ of
$1+ij(2T+\tau_0)$ for some listed pair $(\xi,j)$.
\[
\begin{array}{@{}llcc@{}}
\toprule
\text{case}&(\xi,j)&\kappa_0&\gamma\\
\midrule
\text{any }\pi &(\chi,1)&0.707107&0.8138\\
 A^3\pi\text{ cuspidal}&(\chi^j,j),\quad 1\le j\le5
                  &0.69645&0.847\\
 \Ad\pi\text{ cuspidal},\ A^3\pi\text{ noncuspidal}
                   &(\chi,1)&0.69645&0.847\\
 \text{quadratic self-twist }\eta
                   &(\chi,1),\,(\chi\eta,1)&1/2&1.5295\\
\bottomrule
\end{array}
\]
In particular a fixed zero-free half-plane $\Re s>1-\delta_0$,
$\delta_0>0$, for the indicated characters suffices to exclude
all such exceptions. Under that hypothesis the Jensen assertion
\eqref{jensen} holds with $R_n=\exp(2n+\gamma\sqrt n)$.
\end{theorem}

A principal character in the table requires the zeta function.
The statement is independent of the treatment of any fixed finite
set of Euler factors. An RH theorem for the indicated Dirichlet
functions would more than suffice. In the terminology of
\cite[Theorem 2.8(ii) and Lemma 5.6]{SAC}, the corresponding
positive forms can be read as two-axis intersection lengths with
one adjusted width zero. That interpretation already uses arithmetic
zero location \cite[\S5.1]{SAC}. We give a direct local argument
so that the precise analytic dependence is visible.

\subsection{A local estimate}
Fix a character $\xi$, possibly principal. Suppose $L_0\to\infty$,
$|U|\to\infty$, $\log(2+|U|)\ll L_0^2$, and that disks about
$1+iU$ of radii $C\log L_0/L_0$ are eventually zero-free
for each fixed $C$. For a smooth $\varphi$ supported in
$[A,B]\subset(0,\infty)$ we claim
\begin{equation}\label{phasetest}
 \frac1{L_0}\sum_{p,m\ge1}\frac{\log p}{p^m}\xi(p)^m p^{-imU}
                         \varphi(m\log p/L_0)=o(1).
\end{equation}
Set $V(w)=\int\varphi(t)e^{wt}dt$ and
$D_U(w)=-L_0^{-1}(L'/L)(1+iU+w/L_0,\xi)$.
By inversion the left side is the integral of $V(w)D_U(w)$
on $\Re w=1$ with measure $dw/(2\pi i)$. There $D_U=O(1)$
by comparison with $-\zeta'/\zeta$. Put $h=C_4\log L_0$,
$C_4>8/A$. Insert $e^{Aw^2/(2h)}$ at cost $o(1)$ by dominated
convergence and truncate at $|\Im w|\le2h$.
The disk $|w-1|\le4h$ contains no zero or pole for large
indices. In particular it stays away from the pole at $s=1$
even in the principal case, because $|U|\to\infty$.
A logarithm there has real part $O(L_0^2)$ by polynomial
growth and value $O(\log L_0)$ at the center by the Euler series.
Borel--Carath\'eodory and Cauchy give $D_U\ll L_0^2/h$ for
$|w-1|\le3h$. Move to $\Re w=-h$. On that side the other
factors cost $O(e^{-Ah/2})$ and on the joining segments
$O(e^{-3Ah/2})$. This proves \eqref{phasetest}.

\subsection{Recovery from two disjoint profiles}
There is an alternative derivation of \eqref{phasetest} if
one assumes the positive comparison in \cite[Theorem 2.8(ii),
Definitions 5.2 and 5.4, Lemma 5.6]{SAC}. We give it to identify
the part of the geometric data that is sufficient. At a finite
abelian level use probability Haar measure on the group $G$.
In balanced coordinates $f(t,g)=e^{t/2}p(t,g)$, putting one
adjusted width equal to zero identifies a first cohomology
length with the nonnegative quadratic form $Q(f)$ of that paper.
Besides a product of the two pole integrals against $e^{\pm t/2}$
and an archimedean Fourier form of weight
$O_G(1+\log(2+|\eta|))$, its explicit formula has the term
\[
 -\sum_{p,m\ge1}\frac{\log p}{p^{m/2}}
   \int f(t,g)\,\E_{p,m} f(t+m\log p,gk)\,dt\,dg .
\]
Here the average is over $k$ in the Frobenius coset and acts by translation
by the $m$th Frobenius power at good places. In this paragraph
$p$ in sums denotes a rational prime.

Choose a smooth real $\rho$ of integral one supported in $[-1,0]$
and consider the profiles
\[
 f(t,g)=\xi(g)e^{-iUt}e^{t/2}\rho(t),\qquad
 h(t,g)=\xi(g)e^{-iUt}e^{-t/2}\varphi(t/L_0)/L_0 .
\]
Here $\xi$ denotes the character in \eqref{phasetest} with
the Frobenius convention of the explicit formula.
Extend the real polarization sesquilinearly, conjugate-linear in
the first argument. Thus the surviving product in $2Q(f,h)$ is
$\overline{f(t,g)}h(t+m\log p,gk)$.
For a modulated envelope $e(t)$ the absolute Fourier cost is
$O_G((1+\log(2+|U|))\|e\|_2^2+\|e'\|_2^2)$ by Plancherel.
Thus the first cost is polynomial in $L_0$ and the second is
exponentially small. The pole integrals for $f$ are bounded.
For $h$ one is exponentially small and the other is
$O_N((L_0|U|)^{-N})$ by integration by parts. The diagonal
prime terms for $f$ have bounded displacement. For $h$ they
are bounded by
\[
  O\left(L_0^{-2}e^{-A L_0}
           \sum_{p^m\le e^{B L_0}}(\log p)p^{-m}\right)
       = O(e^{-A L_0}),
\]
using the logarithmic derivative of zeta at $1+1/L_0$.
By Cauchy--Schwarz for $Q$, the mixed term $2Q(f,h)$ tends
to zero, as do its pole and archimedean parts separately.
Only translation from the first support to the second is
possible. Hence the mixed prime term gives \eqref{phasetest}
up to sign, with $\varphi(u/L_0)$ replaced by
$\int\rho(t)\varphi((t+u)/L_0)\,dt$, $u=m\log p$.
The difference is uniformly $O(1/L_0)$ on a fixed enlarged
scaled support of bounded normalized mass. Ramified primes
contribute $O(1/L_0)$. This derivation uses the stronger
positive comparison only as an alternative input. The local
disk argument above requires no synthetic construction.

\subsection{The phase and the absolute value}
If the first assertion of \Thm{phasegain} fails, choose a sequence
of exceptions for which every indicated zero distance divided by
$\log n/\sqrt n$ tends to infinity. By \Lem{boundary} and the
proof of \eqref{forced}, we may take $L_0=1/\delta\sim2\sqrt n$
and extract a limit $h$ in \eqref{profile}.
For any nonnegative $\varphi$ of integral one as above use
the weights $(\log p)\varphi(m\log p/L_0)/(L_0p^m)$ on good
powers, normalized to a probability. Their total mass before
normalization tends to one by the zeta pole.
At a sampled prime power put
\[
 V=a_{pm}p^{-imT},\quad z=\chi(p)^m p^{-im(2T+\tau_0)},
 \qquad A_0=|V|.
\]
Then $V=z\overline V$ by \eqref{satake}.
Choose a rotation $\zeta_0$ making the mean nonnegative real
and write $\zeta_0^2z=e^{2i\theta}$, $t=|\cos\theta|$.
We have $|\E V|\le\E(A_0t)$. Each test $(\chi^j,j)$ gives
$\E z^j=o(1)$ by \eqref{phasetest}, uniformly after the
constant rotation. In the first row, $\E A_0^2\to1$ and
$\E t^2\to1/2$, so Cauchy--Schwarz suffices.

If $\eta$ is a quadratic self-twist, $V$ vanishes off
$D=\{\eta(p)^m=1\}$. The two tests give $\E(\mathbf1_D z)\to0$,
hence $\E(\mathbf1_D t^2)\to1/4$ and the bound $1/2$.
In the third row $A_0\in\{0,1,2\}$, with limiting masses
$1/4,2/3,1/12$ by its second and fourth moments.
Since $A_0=\mathbf1_{A_0>0}+\mathbf1_{A_0=2}$,
the limiting upper bound is $\sqrt{3/8}+1/12<0.69645$.

In the second row the arithmetic moments of $A_0^2$ up to
order three tend to $1,1,2,5$, starting with order zero.
Use the following elementary inequality, certified in
Appendix~\ref{numbers}, with $T_j$ denoting the Chebyshev polynomial.
\begin{equation}\label{dualpoly}
 10^8 at\le \sum_{j=0}^3 q_j a^{2j}+
                   \sum_{j=1}^5 c_j T_{2j}(t),
 \qquad a\ge0,\quad0\le t\le1,
\end{equation}
\[
 \begin{aligned}
 (q_0,q_1,q_2,q_3)&=(28398340,48865009,-4406078,238761),\\
 (c_1,\ldots,c_5)&=(29592434,1421855,287961,89534,28734).
 \end{aligned}
\]
The five Chebyshev terms have vanishing limits in expectation
because $T_{2j}(t)=\Re(\zeta_0^{2j}z^j)$. Thus the upper bound
is $0.69644998$. All row bounds hold against every such
$\varphi$. By differentiation of measures, $|h|\le\kappa_0$
almost everywhere in the respective cases.

\subsection{A comparison after passage to the limit}
One cannot simply change the mass in \eqref{mass}. Instead put
$V_0(x)=|G_h(x)|/P_{\kappa_0}(x)$ and
$W_0(x)=\sup_{y\ge x}V_0(y)$ for $x>b_{\kappa_0}$.
Equations \eqref{Gode} and \eqref{convP} imply that
$P_{\kappa_0}(W_0-V_0)$ is nonnegative and nondecreasing by
the argument of \Lem{ray}. At infinity
$|A_h(x)|/x^{\kappa_0}$ is nonincreasing by \eqref{profile}.
The vertical variation bound gives
$G_h(x)/A_h(x)=1+O(1/x)$ and
$P_{\kappa_0}(x)/x^{\kappa_0}=1+O(1/x)$.
Consequently $W_0-V_0=O(1/x)$ and the product tends to zero
since $\kappa_0<1$. This also proves finiteness of the running
supremum. Thus $G_h$ has no real zero to the right of
$b_{\kappa_0}$. But $x_0+q_0\ge-\gamma/2>b_{\kappa_0}$
by Appendix~\ref{numbers}, contradicting \eqref{forced}.
The numerical inequalities are strict, so the same proof gives
a slightly larger coefficient of $\sqrt n$. Under the fixed
zero-free hypothesis the resulting larger height exceeds
$nR_n$ for large $n$, and \eqref{sector} gives the Jensen
assertion. This proves \Thm{phasegain}.

\subsection{An infinite-order example}
Take $K=\Q(\sqrt5)$, $\epsilon=(1+\sqrt5)/2$. For a fixed
integer $j\ge1$ define
\[
 \psi_j((\alpha))=
   |\alpha/\sigma(\alpha)|^{\pi i j/\log\epsilon},
\]
where $\sigma$ is the nonidentity automorphism of $K$.
The Minkowski bound $\sqrt5/2<2$ gives class number one, and
multiplication by a fundamental unit changes the absolute ratio
by $\epsilon^{\pm2}$. The real quadratic construction
\cite[Appendix A.1]{HK} gives a level-five Maass cusp form with
central character and quadratic self-twist $\chi_5$.
Its two opposite nonzero archimedean exponents cannot be made
algebraic by a common norm twist. Only $\zeta$ and
$L(s,\chi_5)$ occur as auxiliary functions in the last row.
No RH assertion for $L_K(s,\psi_j)$ is needed.

A different input changes the coefficient of $n$ itself.
If one takes the strip theorem of Liu~\cite[Theorem 1.1 and
\S1.2]{Liu} with its stated inputs, then for a fixed unitary
Hecke character one may use
$\Delta\le0.8475127441296088-1/2$. For the above degree-two
example, \Thm{speed} gives ordinary simplicity and reality through
$\exp(2.8775n)$ and \Thm{heat} gives all heights for $c=0.0151$.
This last deduction is conditional on that strip result.

\section{Changing the factor at a single prime}\label{prime}

We give fixed examples attaining the upper heat constant.
Here the degree can be kept at two, and the exceptional zeros
are simple. Take $a=1/2$ and a fixed rational prime $p$. Put
\begin{align}
 P_p(z)&=p^z+p^{-z}-p^{1/2}-p^{-1/2},\notag\\
 F_*(z)&=P_p(z)\Phi(a+z),\qquad H_*(t)=F_*(it),\label{star}\\
 P_p(s-a)&=p^{s-a}(1-p^{-s})(1-p^{1-s}).\label{local}
\end{align}
Here $\Phi(s)=B(s)L(s)$ is the phase-normalized completion of
one of the three entire functions listed below. Here $B$ is written
in the $s$ coordinate.
\begin{enumerate}
\item a fixed standard unitary cuspidal function on $\GL_2/\Q$,
including a Maass form,
\item a primitive nonprincipal Dirichlet function, or
\item the square of the Dirichlet beta function
$\beta(s)=L(s,\chi_{-4})$.
\end{enumerate}
The first and third cases have degree two and the second degree
one. The exponential in \eqref{local} changes the conductor and
normalizing scalar. The remaining two factors change the finite
series at $p$. The new completion has \eqref{input}, with
$\Delta=1/2$ attained on both vertical lattices
$z=\pm1/2+2\pi i j/\log p$. The local change can be written as
$\det(1-p^{-s}\operatorname{diag}(1,p))$. Its period in imaginary
height is $2\pi/\log p$. Compare the time period $\log p$ in
Deninger's dynamical construction \cite[Theorem 6.1]{Den}
and the differential of a local return in \cite[\S1.3]{SACIV}.
Here only the determinant and its period are used. The numerator
in \eqref{local} distinguishes the modification from the
primitive standard function.

\begin{theorem}[A fixed local change]\label{main}
For every one of the fixed examples \eqref{star},
\begin{equation}\label{fixedlim}
                 \lim_{n\to\infty} n\Lambda_n(H_*)=1/32 .
\end{equation}
More precisely, fix $0<r_0<1/4$. There is $K\ge1$ such that
for all sufficiently large $n$, with $b=K/n$, one may take
any $r$ subject to
\[
 r_0\le r\le a-b,\qquad c=r(a-b-r)/2,\qquad
 \lambda=n/r,\qquad X=\exp(2\lambda/d).
\]
For a fixed positive fraction of $T_j=2\pi j/\log p$ in
$[X,2X]$, the function $\HH_{c/n}D^nH_*$ has precisely one
zero, counted with multiplicity, in $|t-(T_j-ib)|<b/2$.
The fraction and starting order are independent of $r$.
\end{theorem}

At $r=a-b$ the heat is zero and $\log X=4n/d+8K/d+O_K(n^{-1})$.
The disks are disjoint for large $n$ and reality supplies their
conjugates. Thus the gain in \eqref{window} fails after this
change even when the underlying standard function is fixed.
At $r=(a-b)/2$ the heat is largest, giving
\begin{equation}\label{nlow}
 n\Lambda_n(H_*)\ge (1/2-K/n)^2/8
       =1/32-K/(8n)+K^2/(8n^2).
\end{equation}
Together with \Thm{heat} this proves \eqref{fixedlim}.

For example, take Ramanujan's normalized cusp form $\Delta_{\rm mod}$
of weight twelve and level one. The corresponding modified finite
series is the normalized Mellin series of the level-$p^2$ oldform
\[
 g(z)=\Delta_{\rm mod}(z)-(p+1)p^{11/2}\Delta_{\rm mod}(pz)
                              +p^{12}\Delta_{\rm mod}(p^2z).
\]
Indeed dilation by $m$ multiplies the series by $m^{-s-11/2}$.
With conductor factor $p^s$ one uses $g/\sqrt p$ for the exact
completion $F_*(s-a)$. The Fricke operator interchanges the
outside terms and fixes the middle term. At $p=2$ this is the
conductor-four polynomial family in Molteni
\cite[\S5, proof of Theorem 3(ii)]{Molteni}. We use its displayed
factorization only, since the chosen polynomial vanishes at one.
See also Booker and Thorne \cite[remarks after Theorem 1.2]{BT}.
The oldform and the beta-square examples belong to $\Sig$.
They violate the logarithmic coefficient bound of the full
Selberg class at $p$ because of the term $-p^m/m$.
The polynomial $P_p(it)$ on its own loses its constant term
at the first differentiation and leaves only one frequency.

\subsection{Selecting the ordinates}
Write $L(s)=\sum_{m\ge1}A_m m^{-s}$ for the original finite part.
In each case
\begin{equation}\label{coefficients}
 \sum_{m\le M}|A_m|^2\ll M\log^3(2M),\qquad
 \ell_p=\sum_{k\ge0} A_{p^k}p^{-k}\ne0 .
\end{equation}
The second assertion is the original Euler factor at one.
For the Dirichlet cases $|A_m|\le d_2(m)$ and
$d_2(m)^2\le d_4(m)$ by prime powers, where $d_j$ counts
ordered $j$-fold factorizations. For the cuspidal case the
prime-power comparison in \cite[Lemma 2.2 and Appendix A]{ST}
gives $|A_m|^2\le\lambda_{\pi\times\widetilde\pi}(m)$, the
nonnegative Dirichlet coefficient of the diagonal product.
Indeed at a prime expand the exponential of the logarithm.
The partition weights $\prod_j(j^{k_j} k_j!)^{-1}$ for
$\sum jk_j=l$ sum to one by the series for $(1-x)^{-1}$.
Apply Cauchy--Schwarz with these weights and use the
prime-power bound on the squared traces, then multiply over
primes. Evaluation at $1+1/\log(2M)$ and the simple pole suffice.

\begin{lemma}\label{selection}
Put $\lambda=(d/2)\log X$. For all large $X$, a fixed positive fraction
of the grid points $T=T_j$ in $[X,2X]$ satisfy simultaneously
\begin{align}
 |L(1+iT)|&\ge |\ell_p|/2, \label{nonzero}\\
 \sup_{|s-1-iT|\le1/8}|L(s)|&\le C_0,\qquad
 \sup_{\substack{\Re s\ge1/2\\ |\Im s-T|\le 2}}|L(s)|\le C_0\lambda^5
 \label{bounds}
\end{align}
for a fixed $C_0$ depending on $L$ and $p$.
\end{lemma}

\begin{proof}
We give the mean-square estimates to keep track of sampling on this
particular grid. The norm $\|\cdot\|_2$ uses $dt/X$ on
$I=[X-4,2X+4]$. Either sign satisfies
\begin{equation}\label{gauss}
 \left\|\sum_{m\asymp M}d_m m^{\pm it}\right\|_2
       \ll (1+M/X)^{1/2}\left(\sum|d_m|^2\right)^{1/2}
\end{equation}
on a block $M\le m<2M$. Majorize the interval by a constant
times $e^{-t^2/X^2}$. The Fourier kernel is bounded by a constant
times $\exp(-c_0 X^2(m-l)^2/M^2)$, with row sums $O(1+M/X)$.

Let
\[
 V(y)=\frac1{2\pi i}\int_{(2)}e^{w^2}y^{-w}\frac{dw}{w}.
\]
The notation $(u)$ denotes the upward vertical line at $u$.
One has $V(y)=1+O_A(y^A)$ at zero and $V(y)=O_A(y^{-A})$
at infinity for any fixed $A>0$ by contour shift. For $s=\sigma+it$,
$1/2-1/\lambda\le \sigma\le5/4$, write $R(s)=\overline{B(1-\bar s)}/B(s)$.
Shifting the integral with $L(s+w)X^w$ in place of $y^{-w}$
to $\Re w=-\sigma-1$ and reflecting gives
\begin{align}
 L(s)={}&\sum_{m\ge1} A_m m^{-s}V(m/X) \nonumber\\
 &+\frac1{2\pi i}\int_{(\sigma+1)}
 e^{w^2}X^{-w}R(s-w)\sum_{m\ge1}\overline{A_m}m^{s-1-w}\,\frac{dw}{w}.
 \label{afe}
\end{align}
The finite parts are entire of polynomial growth on fixed vertical
strips by absolute convergence on the right, reflection, Stirling
and the Phragm\'en--Lindel\"of principle. Thus the shifts are valid.

Here are details of the estimates. Write $w=u+iv$. For
$\sigma-1/2+2/\lambda\le u\le\sigma+1$,
\[
 |R(s-w)|\ll (1+|t-v|)^{d(1/2-\sigma+u)}.
\]
This uses Stirling's formula
and boundedness at small $|t-v|$, since the numerator gamma factors
have arguments of positive real part. In particular at an exceptional
Maass parameter $\Re\mu_j>-1/2$ in the $\Gamma_{\R}$ convention.
Since $d\le2$ we may replace the exponent by $1-2\sigma+2u$. For $m>X$ keep the integration
line in \eqref{afe}. The norm of the corresponding series, by
\eqref{gauss} and \eqref{coefficients}, is at most a constant times
\[
  \sum_{M\ge X}^{\rm dyadic}
   (1+M/X)^{1/2} M^{-3/2}\log^{3/2}(2M)
   \ll X^{-3/2}\lambda^{3/2}.
\]
The remaining factors under integration cost $O(X^{2-\sigma})$,
including $dv$, by Gaussian decay. Here and in the next
estimate use Minkowski's integral inequality and
$1+|t-v|\ll X(1+|v|)$ on $I$. For $m\le X$ move the finite
sum to $u=\sigma-1/2+2/\lambda>0$. No poles are crossed. Each
dyadic block has norm $O(\lambda^{3/2})$ by \eqref{gauss}, the ratio
is $O((1+|v|)^4)$ uniformly, and $1/|w|\le\lambda$.
Thus the integral in \eqref{afe} has norm
$O(X^{1/2-\sigma}\lambda^4)$.

The first sum in \eqref{afe} has block norms
\[
 \ll (1+M/X)^{1/2} M^{1/2-\sigma}\log^{3/2}(2M)
               \min(1,(X/M)^3).
\]
Hence $\|L(\sigma+it)\|_2\ll\lambda^4$ in the full stated range.
For $3/4\le\sigma\le5/4$ the norm is bounded and, uniformly there,
\begin{equation}\label{trunc}
 \lim_{Y\to\infty}\limsup_{X\to\infty}
 \left\|L(\sigma+it)-\sum_{m\le Y}A_m m^{-s}\right\|_2=0.
\end{equation}
Indeed the integral tends to zero, the terms up to $Y$ converge
in weight to one, and the remaining dyadic tails with $M\le X$
are bounded by a summable multiple of $M^{-1/4}\log^{3/2}(2M)$.
The sum over $M>X$ is $O(X^{-1/4}\lambda^{3/2})$.

Average now over the grid, whose size is comparable to $X$.
The area mean inequality on disks of radius $1/8$ bounds the
mean square of the first supremum in \eqref{bounds} by $O(1)$,
using bounded overlap of the larger disks of radius $1/4$. The same argument
transfers \eqref{trunc} to the grid at $\sigma=1$. For a fixed
Dirichlet polynomial the geometric averages of $m^{-iT_j}$ pick
out exactly powers of $p$ in the limit. The resulting sum converges
absolutely by \eqref{coefficients}. Thus the grid average of $L(1+iT)$
tends to $\ell_p$, and Cauchy--Schwarz gives a positive fraction
satisfying \eqref{nonzero}.

For $1/2\le\Re s\le9/8$, $|\Im s-T|\le2$, use instead disks of
radius $1/\lambda$. The enclosing rectangles for different $T$ have
bounded overlap, so the mean square of this supremum is $O(\lambda^{10})$.
To the right use absolute convergence. Markov's inequality gives
both upper bounds after discarding less than half the favorable
fraction and fixing $C_0$ sufficiently large.
\end{proof}

\subsection{A pair of reflected integrals}

Choose $T$ as in Lemma~\ref{selection} and define
\[
 B_T=B(a+iT),\qquad
 A(w)=\frac{F_*(iT+w)}{B_T e^{\lambda w}} .
\]
All constants in the next estimates are fixed before $K$ is chosen.
On every fixed compact set, Stirling gives
\[
 \frac{B(a+iT+w)}{B_T e^{\lambda w}}
 = e^{\eta_T w}\big(1+O(1/T)\big),\qquad
 \eta_T=\tfrac d2\log(T/X)+d_0^*+i\pi d/4,
\]
where $d_0^*$ is the fixed real constant in \eqref{slope} for $\Phi$.
The bounded parameter $\eta_T$ keeps track of the phase as well as
the real scale. Since $P_p(w+iT)=P_p(w)$, the bounds on the small disk
in Lemma~\ref{selection} imply
\begin{equation}\label{lin}
 A(a)=0,\quad 0<d_0\le |A'(a)|\le d_1,\quad
 \sup_{|w-a|\le1/16}|A''(w)|\le d_2 .
\end{equation}
Here $P_p'(a)=(\sqrt p-1/\sqrt p)\log p$. The upper bounds follow by Cauchy
and the lower bound follows from \eqref{nonzero}.

For $|\Im w|\le2$ and $x=\Re w\ge0$ we also have
\begin{equation}\label{global}
 |A(w)|\le C\lambda^5\exp\{C(1+x)\log(2+x)\}.
\end{equation}
For bounded $x$ this follows from \eqref{bounds} on
the large rectangle. Beyond $x=1$, integrate the logarithmic
derivative of $B$ horizontally. Its real part minus $\lambda$
is bounded above by $C+\log(2+x)$ by the uniform digamma
expansion, and $|P_p(w)|=O_p(e^{x\log p})$. Reflection gives
\[
 A(w)=\frac{\overline{B_T}}{B_T}e^{-2\lambda w}
                \overline{A(-\bar w)} .
\]
Consequently \eqref{global} extends to $-2K/n\le x\le0$
with $|x|$ in place of $x$ and a factor $e^{O_{r_0}(K)}$, since
$\lambda/n=1/r$ is bounded for $n$ large.

Put $u=c/n$ and let $Z$ be standard normal. Gaussian integration separates
the effects of heat and differentiation. Define
\[
 G(v)=\mathbb E\, F_*^{(n)}(iT+v+\sqrt{2u}Z).
\]
Then $i^n G(v)$ is the heated derivative in Theorem~\ref{main} at
$t=T-iv$. This follows from Taylor expansion and the Gaussian moments.
Absolute integration on compact sets follows from the order-one
growth bound and Cauchy's estimate, also for the absolute Taylor
series by taking the Cauchy radius to be twice the shift size plus one.

In Cauchy's formula on the circle of radius $r$, take the part $G_+(v)$
where $\sqrt{2u}Z+r\cos\theta\ge0$. The split is independent of $v$.
The other part equals $(-1)^n\overline{G_+(-\bar v)}$, by reflecting
the increment across the imaginary axis and using $F_*(-\bar z)=\overline{F_*(z)}$.
The common boundary is null even for $u=0$. Write
\[
 R_n(v)=\frac{G_+(v)}{B_T\lambda^n e^{\lambda v+u\lambda^2}},
 \qquad
 K_n(\theta)=\frac{n!}{2\pi n^n} e^{ne^{i\theta}-in\theta}.
\]
Completing the Gaussian square, with $Y=2c/r+\sqrt{2c/n}\,Z$,
yields the identity
\begin{equation}\label{right}
 R_n(v)=\mathbb E\int_{-\pi}^{\pi}
 {\bf1}_{Y+r\cos\theta\ge0}\,
 K_n(\theta) A(v+Y+r e^{i\theta})\,d\theta .
\end{equation}
In particular $Y=0$ when $c=0$.

\begin{lemma}\label{moment}
There is a constant $C_1$ independent of the fixed $K\ge1$ such that
for all sufficiently large $n$ depending on $K$, uniformly for
$|v|\le2b$ and all admissible $r,T$,
\[
        |R_n(v)-A'(a)(v-b)|\le C_1/n .
\]
\end{lemma}

\begin{proof}
The angular integral of $K_n$ is one and the integral of
$K_n(e^{i\theta}-1)$ is zero by coefficient extraction. Also
$|K_n(\theta)|\ll\sqrt n e^{-c_1 n\theta^2}$ on $[-\pi,\pi]$
for some $c_1>0$, by Stirling. Put
\[
 W=Y-2c/r+r(e^{i\theta}-1).
\]
The argument of $A$ in \eqref{right} is $a+v-b+W$.
Against the unrestricted Gaussian and complex angular measure,
$W$ has integral zero and its absolute second moment with respect
to total variation is $O(1/n)$, uniformly since $c\le1/32$ and
$r\le1/2$. Its signed second moment is $(2c-r^2)/n$.

On $|Y-2c/r|+|\theta|\le1/64$ the indicator equals one for
large $n$. Taylor's theorem at $a$ bounds the remainder after
the linear term by $O(d_2(|v-b|^2+|W|^2))$. The integrated bound
is $O(n^{-1}+K^2/n^2)$ with an implied constant depending on the input and $r_0$. The linear term may be integrated over the full domains
with exponentially small error.

For completeness, on the complement of this neighborhood with
the indicator one, \eqref{global} and reflection bound the extra
amplitude by
\[
 C\lambda^5\exp\{O_{r_0}(K)+C'(1+|Y|)\log(2+|Y|)\}.
\]
Indeed the argument has real part at least $-2b$ and imaginary
part of modulus at most $2$. The second moment of the exponential
in $Y$ alone is bounded uniformly by Gaussian integrability,
since the means and variances are bounded. Cauchy--Schwarz and
the Gaussian and angular tail estimates give total error
$O_{K,r_0}(\lambda^5e^{-c_2 n})$ with some $c_2>0$, also for the
point mass at $c=0$. Absorbing the two $K$-dependent errors
for sufficiently large $n$ proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
After division by $B_T\lambda^n e^{\lambda v+u\lambda^2}$ the full
function $G$ becomes
\[
 R_n(v)+(-1)^n\frac{\overline{B_T}}{B_T}
               e^{-2\lambda v}\overline{R_n(-\bar v)} .
\]
On $|v-b|=b/2$ the main linear term has modulus at least
$d_0 K/(2n)$. By Lemma~\ref{moment}, the sum of the two errors,
including the full reflected term, is at most
\[
            \frac1n\left[C_1+e^{-2K}(5d_1K/2+C_1)\right]
\]
because $2\lambda\Re v\ge\lambda b=K/r\ge2K$.
Fix $K$ sufficiently large to make this less than $d_0K/(2n)$.
Rouch\'e's theorem gives exactly one zero counted with multiplicity
in the disk, as asserted. The order of choice is important. The
bounds on the lattice and on the analytic amplitude came first.
\end{proof}

\begin{corollary}[First and last heights]\label{firstlast}
For \eqref{star} and $0\le c<1/32$, set
$r_\pm=(a\pm\sqrt{a^2-8c})/2$. Let $T_{\min}(n)$ be the least
absolute height of an exception of $\HH_{c/n}D^nH_*$. Then
\[
       \frac{\log T_{\min}(n)}{n}\longrightarrow\frac{2}{d r_+}.
\]
Suppose in addition that the original finite part satisfies
$|L(\sigma+iT)|\ll_\eps(2+|T|)^\eps$ for every $\eps>0$,
uniformly for $1/2\le\sigma\le2$. If $0<c<1/32$, the largest
exceptional height satisfies
$\log T_{\max}(n)/n\to 2/(d r_-)$.
\end{corollary}
\begin{proof}
For the upper bound on the first height take the larger solution
of $r(a-b-r)=2c$ in \Thm{main}. For the lower bound use
\eqref{speedbound} and $S(r,c)=r+2c/r$ for $r\ge\sqrt{2c}$.
For the last height fix $r_0<r_-$ small and use the smaller
solution for the lower bound. The set of exceptions at each
positive time here is bounded in height. Indeed, in \eqref{far} with
fixed $n$ and fixed $\tau>0$ the same Gaussian calculation has
residual factor $e^{-\tau(\Im g)^2}$ bounded away from zero.
Let $F_+(v)$ be the positive half of this Gaussian integral
for the modified function at $iT+v$. Keep the exact split
$F_+(v)+\overline{F_+(-\bar v)}$, whose $n$th derivative equals
$F_+^{(n)}(v)+(-1)^n\overline{F_+^{(n)}(-\bar v)}$.
On the full Cauchy circle of
radius $n/\lambda$ applied to $F_+$, with $n\ge1$ fixed, we get
\[
 F_+^{(n)}(v)= B_T^* g^n e^{\tau g^2+gv}(1+o(1))
\]
uniformly for $|v|\le2$, where $B_T^*$ and $g$ use the full
prefactor of the modified function, and $\lambda=\Re g$ in
this argument. Indeed $e^n n!/n^n$ is bounded for fixed $n$.
The analytic relative error has derivative $o(1)$ on $[-1,1]$
by Cauchy. Thus the logarithmic modulus derivative is
$\lambda+o(1)>0$ across the whole strip, and the exactly reflected
pair excludes both kinds of exceptions.

For the remaining upper bound, under the stated growth assumption
the right side of \eqref{rough} can be replaced by
$\lambda|\Re w|+o(\lambda)$ uniformly on compact sets. This follows
from Stirling, reflection and the bounded multiplier on those sets,
using the slope of the full completion, which differs from the
original slope by a constant. For a putative limiting ratio
$0<r<r_-$ we have $r+2c/r>a$. Repeat the bounded-ratio
calculation of \Sec{upper} on a circle of radius $r_n=n/\lambda$
split by the sign of $x+r_n\cos\theta$ as in \eqref{right}.
For real center displacement $b'\ge0$ the upper exponential rate
in units of $\lambda$, after removing the factors of
\eqref{Irate}, is bounded by
\[
 \left|b'+x+r\cos\theta\right|-b'-r-\frac{s_*}2-\frac{x^2}{2s_*},
                 \qquad s_*=2c/r .
\]
It is strictly negative except at $x=s_*,\theta=0$ and,
only when $b'=0$, the reflected point. On the positive half the
stationary point lies strictly beyond $a$, so \eqref{lognorm}
applies. The local phase in the angular variable is now
$e^{i\theta}-1-i\theta$, with second derivative $-1$ at zero.
The same local translation and modulus derivative argument
as in \eqref{analyticphase}--\eqref{Irate} applies on a small
complex neighborhood. Strict losses outside persist there by
continuity, and the Gaussian handles the tails. At $b'>0$ the negative half
has an exponential loss from the same rate bound. At $b'=0$
use exact reflection and the positive logarithmic modulus derivative.
This excludes
the putative exceptions. The extremes of the ratio were excluded
in \Thm{speed}.
\end{proof}

\section{A test that retains a single off-line zero}\label{powers}

The limiting width $\Delta$ forgets finitely many exceptional
pairs. In particular \eqref{rate} alone cannot test the original
critical line. A different order of operations retains each pair.

For a nonzero entire function $g$ of order at most one, put
$\NW(g)=\inf\{u\ge0:\HH_u g\text{ has only real zeros}\}$,
with the empty infimum $+\infty$. This agrees with $\Lambda_0(g)$
on the inputs of \Thm{heat}. We use the nonnegative convention
because the next statement includes functions without a gamma factor.

\begin{theorem}[Growing powers]\label{power}
Let $H$ be a nonconstant real entire function of order at most one.
For any integers $m_n>n$ with
$1<\liminf m_n/n\le\limsup m_n/n<\infty$,
\[
 H\ \text{has only real zeros}
   \quad\Longleftrightarrow\quad
       \liminf_{n\to\infty} n\,\NW\big(D^n(H^{m_n})\big)=0 .
\]
In particular one may take $m_n=2n$.
\end{theorem}

Previous work on differentiated polynomial powers includes
B{\o}gvad, H\"agg and Shapiro~\cite{BHS}. For polynomial
powers under heat see H\"ofert, Jalowy and Kabluchko~\cite{HJK}.
Compare the two directions of Gaussian comparison at vanishing
scaled times in Hall and Vu~\cite[\S5.7]{HV}. The polynomial
case here also follows from the Grace--Walsh--Szeg\H{o} theorem
\cite[Theorem 2.12]{COSW}. We give a local proof for entire
functions.

\begin{proof}
If the zeros are real, so are those of powers and derivatives
by polynomial approximation. Here $D^n(H^{m_n})$ cannot vanish
identically, since a nonconstant $m_n$th power cannot be a
polynomial of degree smaller than $n$. Conversely let $z_0\notin\R$ be a
zero of multiplicity $m$. If the lower limit vanishes, choose a
subsequence and $0<u_n=o(1/n)$ with
$Q_n=\HH_{u_n}P_n$ real-rooted, $P_n=D^n(H^{m_n})/n!$.
One may increase any admissible time by a positive amount by
strip preservation. Cauchy's estimate at radius one and
Gaussian integration give
\[
 |P_n(z)|+|Q_n(z)|\le \exp(C n(1+|z|^{3/2})).
\]
Indeed $C n|y|^{3/2}-y^2/(8u_n)\ll n$ when $nu_n\to0$.
At $z_0$, $P_n$ vanishes to order $j_n=m m_n-n\gg n$.
For $|w|\le\delta<1$, its value at $z_0+w$ is bounded by
$e^{O(n)}\delta^{j_n}$ by the maximum principle on the unit disk.
The Gaussian tail at shifts larger than $\delta$ costs at most
$O(\exp(O(n)-\delta^2/(8u_n)))$. Letting $\delta\downarrow0$
after taking upper limits gives
$n^{-1}\log|Q_n(z_0)|\to-\infty$.

On a fixed disk about $z_0$ disjoint from the real axis,
$Q_n$ has no zeros. Thus
Harnack's inequality applied to a large constant minus
$n^{-1}\log|Q_n|$ gives the same limit uniformly on the half disk.
The inverse Gaussian integral, split at a fixed smaller radius,
gives $\sup|P_n|^{1/n}\to0$ on the quarter disk. Since $j_n=O(n)$,
Cauchy's estimate forces the $n$th root of the modulus of the
coefficient of $(z-z_0)^{j_n}$ in $P_n$ to tend to zero.
But that coefficient is
\[
       \binom{m m_n}{n}\left(H^{(m)}(z_0)/m!\right)^{m_n},
\]
a contradiction.
\end{proof}

For example the derivative of $1+t^2$ immediately loses its
nonreal pair. Taking powers before differentiation prevents that
loss. The fixed-input estimate \eqref{rate} does not provide
the required little-oh estimate on this growing family.

\appendix
\section{Rational checks of the constants}\label{numbers}

\subsection{Zeros of the comparison function}
Here are reproducible bounds using only rational operations.
Put $d_0=1-\kappa$, $M_t=\int_0^\infty u^t e^{-u^2/2}\,du$
for $t>-1$ and $m(t)=M_t/M_{t-1}$ for $t>0$.
Log-convexity makes $m$ increasing. By integration by parts
$m(t)m(t+1)=t$ and $m(t+2)=(t+1)m(t)/t$.
Thus $t^2/(t+1)\le m(t)^2\le t$.
For $t>1/2$ the ratio $(t-1/2)/m(t)^2$ increases in steps
of two to one, since
$t^2(t+3/2)-(t+1)^2(t-1/2)=1/2$.
It follows, for $0<l\le d_0\le h$, that
\[
 m(d_0)^2>(l+120-1/2)
           \prod_{j=0}^{59}\left(\frac{l+2j}{l+2j+1}\right)^2.
\]
By \eqref{recur} and \eqref{negorder}, at $0<s<1$,
\begin{align*}
 \Gamma(d_0)P_\kappa(-s)/M_{d_0}
   &=1-\kappa\sum_{j\ge1}u_j,\\
 u_1&=s/m(d_0),\qquad u_2=s^2/2,\qquad
 u_{j+2}=u_j\,\frac{s^2(j+d_0-1)}{(j+1)(j+2)} .
\end{align*}
The ratio two apart is at most $1/6$. In the table the column
$R$ bounds $1/m(d_0)$ from above by the product just given.
Use $s=\gamma/2$, $v_1=sR$, $v_2=u_2$ and the same recurrence
with $h$ replacing $d_0$. The last column is a strict upper bound
for $(1-l)(\sum_{j=1}^{26} v_j+(v_{25}+v_{26})/5)$.
All terminating decimals denote rationals.
\[
\begin{array}{@{}lrrrrr@{}}
\toprule
 \kappa & l & h & \gamma & R & \text{upper bound}\\
\midrule
2/\sqrt5&.1055728&.1055729&.27375&8.096956&.999989\\
.707107&.292893&.292893&.8138&3.241530&.999944\\
.69645&.30355&.30355&.847&3.144734&.999819\\
.5&.5&.5&1.5295&2.092109&.999672\\
\bottomrule
\end{array}
\]
Thus $P_\kappa(-\gamma/2)>0$ and $\gamma<-2b_\kappa$
in every row.

\subsection{The five-character inequality}
To verify \eqref{dualpoly}, for $a\ge3$ its right derivative in
$a$ exceeds $10^8$. Indeed $2q_1+4q_2 y+6q_3 y^2$ is increasing
for $y\ge9$ and three times its value at nine exceeds $10^8$.
For $0\le a\le3$, put $a=3x$, subtract the left side and form
the coefficient array $p_{ij}$ in $x^i t^j$, using
$T_0=1,T_1=t,T_{j+1}=2tT_j-T_{j-1}$.
The Bernstein array on the unit square has bidegree $(6,10)$ and
entries
\[
 B_{ij}=\sum_{u\le i,v\le j} p_{uv}
 \frac{\binom i u\binom j v}{\binom6u\binom{10}v}.
\]
This identity follows by taking binomial factorial moments.
A nonnegative array certifies the inequality on its square,
since the Bernstein basis is nonnegative. The following finite
calculation specifies the complete subdivision.

\begin{quote}\small\ttfamily
Check(B,k)\\
\quad if min(B) >= 0, record one leaf at depth k and return\\
\quad assert k < 9\\
\quad bisect all rows of B at their midpoints\\
\quad bisect all columns of both resulting arrays\\
\quad for each of the four arrays A, call Check(A,k+1)
\end{quote}

For a row of degree $m$ construct successive rows by replacing
neighbors by their averages. The leftmost entries in order and
rightmost entries in reverse order give the two halves, by the
binomial theorem. Equivalently add instead of averaging and
multiply the endpoints of the $j$th row by $2^{m-j}$, keeping
the common factor $2^m$. Starting at depth zero gives $361$
leaves with counts $1,6,12,26,58,94,85,75,4$ at depths one
through nine. This certifies the polynomial on the whole
rectangle. As a check on its small margin, decreasing $q_0$ by
$600$ makes the inequality false at $(a,t)=(0.53507,0.49656)$.

\Needspace{5\baselineskip}
\pdfbookmark[1]{Disclosure of computational assistance}{disclosure}
\section*{Disclosure of computational assistance}
OpenAI's Codex was used extensively in developing the mathematical
arguments, drafting the text, preparing the checks and reviewing
the literature. Gemini Neon was used to audit the arguments.
The finite computations in Appendix~\ref{numbers} use integer
and rational arithmetic. The analytic proofs have not been
formally verified.

\begingroup
\small
\raggedright
\setlength{\emergencystretch}{2em}
\clearpage
\pdfbookmark[1]{References}{bibliography}

\endgroup
\end{document}